\documentclass[11pt]{article}
\usepackage[letterpaper,hmargin=1in,vmargin=0.98in]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\hypersetup{pdftitle={Poisson spacings for fractions with prime denominators and for sifted lattice directions},pdfauthor={Zhongpai Gao}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\RR}{\mathbb R}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\FF}{\mathbb F}
\newcommand{\TT}{\mathbb T}
\newcommand{\PP}{\mathbb P}
\newcommand{\EE}{\mathbb E}
\newcommand{\SL}{\mathrm{SL}_2}
\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\fa}{\mathfrak p}
\newcommand{\Nm}{\mathrm N}
\newcommand{\ii}{\mathrm i}
\newcommand{\gaps}{\mathbf g}
\newcommand{\bs}{\boldsymbol}
\newcommand{\VV}{\mathcal V}
\newcommand{\GG}{\mathcal G}
\newcommand{\CC}{\mathcal C}
\newcommand{\SSS}{\mathfrak S}
\newcommand{\cent}[1]{\langle #1\rangle}
\newcommand{\ee}{\mathrm e}
\allowdisplaybreaks[2]
\title{\vspace{-1.65em}Poisson spacings for fractions with prime denominators\\and for sifted lattice directions}
\author{Zhongpai Gao}
\date{24 December 2026}
\begin{document}
\maketitle

\begin{abstract}
List the reduced fractions between zero and one whose denominators
are primes up to $Q$. Pick one fraction at random. How far must we
travel to reach the next one? Measured in units of the mean gap,
the distance tends in law to an exponential random variable of
mean one. Any fixed number of successive gaps become independent.
We give an error bounded by a negative power of $\log Q$ for
each fixed order of correlation, including restrictions on the
denominators and on the starting interval. From a uniform point
of the circle, count the entries in the full Farey list up to the
next prime denominator. Dividing this count by $(6/\pi^2)\log Q$
gives the same exponential limit.
A sparse set of prime denominators can have Poisson pair counts
while its four-point counts grow without bound along a subsequence.

At distances of order $Q^{-2}$, integer determinants still leave a
visible trace. We compute the first-gap probability on this scale,
including the transition at the minimum possible separation.
We also find the first correction to the exponential law as the
gap grows out of this range.
We also study directions of lattice points selected by congruence
conditions. We give a sharp condition for a uniform Poisson law
in shrinking sectors. For Gaussian primes we prove upper bounds
on clusters of every fixed size.
\end{abstract}

\section{Introduction}

Write down all reduced fractions strictly between zero and one
with prime denominator at most seven. The list begins
\[
      \frac17,\quad \frac15,\quad \frac27,\quad \frac13,\quad
      \frac25,\quad \frac37,\quad \frac12,\quad\ldots
\]
The gap from $2/7$ to $1/3$ is $1/21$. Its numerator after
cross multiplication is one, the smallest possible positive
integer. The same calculation gives a lower bound $1/Q^2$
for every gap when the denominators are at most $Q$.

For the full Farey sequence this lower bound is comparable with
the mean gap. Keeping only prime denominators increases the mean
gap to about $2\log Q/Q^2$. Does the arithmetic restriction still
affect the chance of finding a neighbor within one mean gap?
We show that this chance tends to $1-e^{-1}$, just as for
independent uniform points. At the shorter scale $1/Q^2$ we
find a different law, in which each possible value of the
cross product contributes a separate term.

Xiong and Zaharescu \cite{XZ} proved that the limiting pair
correlation is Poissonian. Counting pairs gives the average
number of neighbors in a short interval. To find the chance
that the interval is empty, we also need to know how often two,
three or more neighbors occur together. We count these clusters
by expressing all their fractions in one integer basis.
This gives a quantitative estimate at every fixed order.
Section~\ref{sec:steps} returns to the full list. It proves the
waiting law and shows how much a pair count can miss.

\subsection{Fractions with prime denominators}

Write $\TT=\RR/\ZZ$ and let $\cent{t}\in[-1/2,1/2)$ represent
$t\bmod1$. Define
\[
 \mathcal F_Q=\{b/p: 1\le b<p\le Q,\ p\ \mathrm{prime}\},\qquad
 N_Q=\#\mathcal F_Q=\sum_{p\le Q}(p-1)\sim\frac{Q^2}{2\log Q}.
\]
Attach to $b/p$ the mark $u=p^2/Q^2$. It records a denominator
without changing the order of the points on the circle.

\begin{theorem}[Prime denominators]\label{farey}
Let $I\subset\TT$ be a fixed arc of positive length, possibly the
whole circle, and choose $U$ uniformly in $I$. As $Q\to\infty$,
\[
   \{(N_Q\cent{b/p-U},p^2/Q^2):b/p\in\mathcal F_Q\}
\]
converges locally to a Poisson process of intensity $dt\,du$ on
$\RR\times[0,1]$, with convergence of all joint factorial moments
on bounded boxes. If the starting point is drawn uniformly
from $\mathcal F_Q\cap I$, the next $j$ circular gaps multiplied by
$N_Q$ converge jointly to independent exponential variables of mean
one, for every fixed $j$. The $j+1$ marks converge to independent
uniforms, independent of the gaps.

For any fixed integer $m\ge1$, the residues of the denominators
modulo $m$ may be included as additional marks. In the limit they are
independent and uniform on $(\ZZ/m\ZZ)^\times$, independently of
all the other coordinates.
\end{theorem}

Here and below local convergence means convergence of the counts
in any finite collection of disjoint bounded boxes with boundaries
of measure zero. For example, the asymptotic probability of finding
no fraction in $[U,U+s/N_Q]$ is $e^{-s}$ for each fixed $s>0$.
Restricting the denominators to one fixed reduced residue class
gives the same assertions with $N_Q$ replaced by $N_Q/\varphi(m)$.
This follows by restricting the marked correlations to that class
and rescaling the displacements.

\paragraph{How quickly do the counts converge?}
Let $H=Q^2/N_Q\sim2\log Q$ and take a fixed integer $k\ge2$.
For each ordered list of $k$ distinct fractions $x_1,\ldots,x_k$,
record their marks and the $k-1$ signed distances
$N_Q\cent{x_i-x_1}$ for $i\ge2$. Count lists with $x_1\in I$
whose records belong to a box $F$, then divide by $N_Q|I|$.
Write the result as $C^I_{k,Q}(F)$. For the optional residue
marks, use counting probability on the units modulo $m$ in
the volume $|F|$. Theorem~\ref{farey} has the quantitative form
\begin{equation}\label{boxrate}
 C^I_{k,Q}(F)=|F|+
 \begin{cases}
 O_{k,m,B}(H^{-d_k}), & I=\TT,\\
 O_{k,m,B}(|I|^{-1/2}H^{-c_k}), & |I|\ge H^{-2c_k},
 \end{cases}
 \qquad
 d_k=\frac{1}{32(k-1)},\quad
 c_k=\frac{1}{128k(2k-1)} .
\end{equation}
The bounds are uniform over boxes with distances in $[-B,B]$,
for fixed $B$. In the second line the arc may move. The constants
can be ineffective. We make no claim of optimal exponents.
The number of entries is fixed before $Q$ tends to infinity.
In particular \eqref{boxrate} alone gives no fixed logarithmic
rate for the entire gap distribution.

\paragraph{The smallest gaps.}
Let $G_Q$ be the clockwise gap from a uniformly chosen fraction
on the whole circle, multiplied by $N_Q$. For fixed $x>0$,
\begin{equation}\label{edgegap}
 H\,\PP(G_Q\le x/H)
   =4\sum_{1\le h\le x}
       \left(1-\frac h x+\frac h x\log\frac h x\right)
      +O_x(H^{-1}) .
\end{equation}
For example, the sum vanishes for $x\le1$. For $1<x<2$ only
the determinant $h=1$ contributes. We also prove
\begin{equation}\label{shortgap}
          \PP(G_Q\le s)=s+O(s^2+H^{-1})\qquad(0<s\le1).
\end{equation}
For $x\to\infty$ with $x=o(H^{64/127})$ we obtain the sharper formula
\[
 \PP(G_Q\le x/H)=1-e^{-x/H}-2/H+o(1/H).
\]
In particular the uniform distance between the gap distribution
and the exponential law is at least $(2-o(1))/H$. The proofs of
\eqref{boxrate}--\eqref{shortgap} appear in
Sections~\ref{sec:primefr} and~\ref{sec:prob}.

One can also ask how close to an integer the best prime multiple
of $U$ comes. Write $\|t\|_{\TT}=|\cent{t}|$. We will see in
Section~\ref{sec:hits} that
\begin{equation}\label{closest}
    \PP\left(2\pi(Q)\min_{p\le Q}\|pU\|_{\TT}>s\right)
        \longrightarrow e^{-s}\qquad(s\ge0),
\end{equation}
where $\pi(Q)$ counts the primes up to $Q$.

\subsection{Directions selected by congruences}

Let $R=\sqrt X$, and let $B$ be a fixed real $2$ by $2$ matrix
with $D=\det B>0$. Represent a line by a primitive vector
$v\in\ZZ^2$ up to sign. Its angle and squared radial coordinate are
\[
    \theta(v)=\frac{\arg(Bv)}{\pi}\pmod1,\qquad
    u(v)=\frac{|Bv|^2}{X}.
\]
For each prime $p\le z$ choose a proper subset
$\Omega_p\subset\PP^1(\FF_p)$ of at most $A$ directions, where
$A\ge1$ is fixed. These sets may depend on $X$. The surviving
directions and their predicted full-circle count are
\begin{align}
 \VV&=\{v\text{ primitive up to sign}:\ |Bv|\le R,\
              [v\bmod p]\notin\Omega_p\ (p\le z)\},\notag\\
 \alpha_p&=1-\frac{|\Omega_p|}{p+1},\qquad
 V=\prod_{p\le z}\alpha_p,\qquad
 M=\frac{\pi X}{2D\zeta(2)}V . \label{size}
\end{align}
For example, if we exclude the solutions of $a^2+b^2=0$ modulo
each prime, $V\asymp 1/\log z$. Thus removing small factors from
the squared norms thins out the set even if $z$ grows very slowly.

We allow the observing arc $I$ to move and shrink. Write $\ell=|I|$
in turns on $\TT$, with $0<\ell\le1$, and use the center of $I$
as the parallel direction. Write $w_\parallel,w_\perp$ for the
corresponding orthonormal coordinates, with positive orientation.
The quantity governing the allowable sieve is
\begin{equation}\label{height}
 S=R\min_{v\in\ZZ^2\setminus\{0\}}
        \sqrt{\ell^2(Bv)_\parallel^2+(Bv)_\perp^2}.
\end{equation}
For a full circle $S$ is a fixed multiple of $R$. In a short arc
a short vector almost parallel to the center decreases $S$.

\begin{theorem}[Sifted directions]\label{main}
Suppose $S\to\infty$ and $z\ge2$ with $\log z=o(\log S)$.
Then $\#\{v\in\VV:\theta(v)\in I\}\sim M\ell$.
For $U$ uniform in $I$ the process
\[
              \{(M\cent{\theta(v)-U},u(v)):v\in\VV\}
\]
converges locally to the unit intensity Poisson process on
$\RR\times[0,1]$ if and only if
$V\to0$. In this case the factorial moment and consecutive gap
conclusions of Theorem~\ref{farey} for positions and radial
marks hold as well, with scale $M$ and starting point
uniform among the survivors in $I$.

The cutoff condition is sharp for a guarantee over all the choices
of excluded directions. For any sequence of sectors with
$S\to\infty$ and cutoffs $z\to\infty$ for which
$\limsup \log z/\log S>0$, there are choices with at most one
excluded line per prime and $V\to0$ for which the indicated
Poisson limit at scale $M$ fails.
\end{theorem}

The converse uses a sieve on just one coordinate in a basis
adapted to $I$. Buchstab's function gives the resulting change in
density. When $z=X^{o(1)}$, the actual full-circle count is still
asymptotic to $M$, so this change may be confined to the sector.

For any center one has $R\ell\ll_B S\ll_B R\sqrt\ell$.
The lower bound is immediate and we prove the upper bound in
Section~\ref{sec:sector}. For $B$ the identity and a fixed rational
slope, $S\asymp R\ell$. For a badly approximable slope,
$S\asymp R\sqrt\ell$ since $|v_\perp|\gg1/|v|$ for every
nonzero $v\in\ZZ^2$. Here one can average over arcs as short as
$X^{-1+\eps}$ for any fixed $\eps>0$ and a cutoff $z=X^{o(1)}$.

For $|Bv|^2$ a primitive positive definite integral binary
quadratic form, exclude its zeros modulo $p$. For $p$ not
dividing twice the discriminant $\Delta$, the number of excluded
lines is $1+(\Delta/p)$ in Legendre symbol notation. Thus
$V\asymp 1/\log z$ by Mertens' theorem in progressions, and any
$z\to\infty$ with $\log z=o(\log S)$ gives the Poisson limit.

\subsection{Correlations and Gaussian primes}

For a finite set $\mathcal P$ of points $(\theta,u)$ define
\begin{equation}\label{corr}
 \CC_k^I(\mathcal P,L;f)=\frac1{L\ell}
 \sum_{\substack{v_1,\ldots,v_k\in\mathcal P\\ \theta_1\in I}}^{\ne}
 f\left((u_i)_{i=1}^k,(L\cent{\theta_i-\theta_1})_{i=2}^k\right).
\end{equation}
The sum is over ordered tuples of distinct points.
The test $f$ is nonnegative, bounded, Borel, Riemann integrable and
compactly supported on $[0,1]^k\times\RR^{k-1}$. Its integral uses
Lebesgue measure, with uniform probability on any finite marks.
For $I=\TT$ we drop the superscript. We will prove that the
correlations in Theorems~\ref{farey} and \ref{main} tend to
$\int f$ at the indicated scales in the Poisson cases.

Let $\GG_X$ be the split prime ideals of $\ZZ[\ii]$ of norm at most
$X$. Each rational prime $p\equiv1\bmod4$ contributes two ideals.
For a generator $v=a+b\ii$ put
\[
 \theta(\fa)=2\arg(v)/\pi\pmod1,\qquad u(\fa)=\Nm\fa/X,
 \qquad N=\#\GG_X\sim X/\log X .
\]
Multiplication by $\ii$ does not change these coordinates.

\begin{theorem}[Gaussian prime correlations]\label{primes}
There is an absolute constant $C$ such that for each fixed $k\ge2$
\begin{equation}\label{primb}
     \limsup_{X\to\infty}\CC_k(\GG_X,N;f)\le (Ck)^k\int f .
\end{equation}
For $0<\delta\le1$ the number of ordered distinct $k$-tuples
whose other angles lie within $\delta$ of the first is
\begin{equation}\label{small}
                   \ll_k N(N\delta)^{k-1}.
\end{equation}
For any moving arc $I$ with $\ell\ge X^{-1/2+\eps}$,
$0<\eps<1/2$ fixed, \eqref{primb} holds for $\CC_k^I$ with
$C$ replaced by $C/\eps$. All the assertions hold also if the angle
$\theta$ is replaced by $2\theta\bmod1$, which identifies
directions differing by a rotation of $\pi/4$.
\end{theorem}

The bound in \eqref{primb} allows separate small intervals around
different prescribed displacements and independent restrictions
on the norms. The constant in \eqref{small} is uniform even when
$N\delta$ tends to zero. These are upper bounds. The question of
Poisson statistics for Gaussian prime angles remains open.

\begin{corollary}\label{orders}
For either choice of angle in Theorem~\ref{primes}, let $Z_X(s)$
count split prime angles in a uniformly placed
arc of length $s/N$, and write $(z)_k=z(z-1)\cdots(z-k+1)$.
Then
\[
 \EE(Z_X(s))_k\ll_k s^k\quad(0<s\le N),\qquad
 \limsup_{X\to\infty}\EE(Z_X(s))_k\le (Ck)^k s^k
                  \quad(s>0\ \mathrm{fixed}).
\]
Every subsequential limiting law for fixed $s$ has a finite
exponential moment. Every subsequential joint law of $j$ consecutive
gaps from a uniformly chosen split prime angle, multiplied by $N$,
has a density bounded by $(C(j+1))^{j+1}$.
\end{corollary}

For example, the chance of two or more split prime angles in
a random arc of length $s/N$ is $O(s^2)$ for $s\le1$. At $s=1$
a positive proportion of arcs are occupied, by the second moment
bound. We discuss the effect of including inert primes in
Section~\ref{sec:gauss}.
\subsection{Earlier results}

Boca and Zaharescu \cite{BZ} computed all correlations for
the full Farey sequence. Welch \cite{Welch} asked how many
Farey fractions one must pass to reach a prime denominator.
For prime denominators Xiong and Zaharescu \cite{XZ} proved
the pair law. Their later paper \cite[Lemma 2.1]{XZlocal}
also gives a local two-point estimate with smooth weights and
error $O_{H,G}(Q^2/\log^2 Q)$ in their notation.
Xiao \cite[Theorem 2.4]{Xiao} expressed higher correlations
for sets of prime denominators through a simultaneous congruence
count. Lu \cite{Lu} studied pairs for products of primes in
short intervals.

Our focus is on arbitrary fixed orders, box restrictions and
successive gaps. The exponents in \eqref{boxrate} are deliberately
conservative. We do not improve the smooth pair error just cited.
For higher orders, fixing the denominators first leaves several
congruences to solve at once. Instead we fix small determinants
and count primes represented by linear forms in two variables.
Since the coefficients grow with $Q$, we derive the required
uniformity from Leng \cite{Leng} and Tao and Ter\"av\"ainen
\cite{TT}. Averaging over a continuous slope then controls the
local factors quantitatively. This last step is important when
the observation window changes with $Q$.

Boca, Cobeli and Zaharescu \cite{BCZ} proved the existence of
spacing laws for visible points in expanding planar regions.
Marklof and Str\"ombergsson \cite{MS} described local directional
statistics in terms of random lattices. Waxman and Yesha \cite{WY}
showed how the slope affects the count of all lattice points in
thin sectors. Here the search for a short vector in \eqref{height}
serves two purposes. It gives coordinates for counting nearby
surviving points and a specific family of excluded lines at the
threshold. Kurlberg and Lester \cite{KL} proved Poisson spacing
statistics on individual circles along a density-one sequence of
admissible squared radii. Our points lie in a disk and the thinning
comes from varying congruence conditions.

For Gaussian primes, Rudnick and Waxman \cite[Sections 1.2 and
2.3]{RW} studied the variance of the number of angles in short
arcs. In particular, their Proposition 2.2 treats arc lengths
$o(1/X)$ using separation. J\"arviniemi and Ter\"av\"ainen
\cite[Propositions 6.2 and 6.4, Remark 6.3]{JT} obtained a closely
related upper bound for pairs with nearby angles in short norm
intervals, including sifted almost primes. They express closeness
by a small determinant and apply a sieve with a Kloosterman sum
estimate. Their remark addresses removal of the diagonal.
Our bounds treat an arbitrary fixed number of points, with
individual restrictions on displacements and radii.

The averaging of local factors follows the principle of Gallagher's
argument for prime tuples \cite{Gal}. Granville and Kurlberg
\cite{GK} studied Poisson spacings in subsets of residue rings
built by the Chinese remainder theorem. In the present setting the
exceptional primes divide determinants of pairs of columns that
range over a strip of bounded width. Section~\ref{sec:average}
gives an estimate for this average. Section~\ref{sec:primefr}
applies it to linear forms taking prime values. For general
directions we also need to sieve integral bases in $\SL$, a
particular case of the setting studied by Nevo and Sarnak
\cite{NS}. We carry this out in coordinates adapted to the
sector, in Sections~\ref{sec:sector}--\ref{sec:return}.

\section{One basis for a cluster of points}\label{sec:avgintro}

Consider $2/5$, $2/3$ and $1/2$, written as columns with the
denominator first. The first and last columns form a basis of
determinant one. The middle column has coordinates $(-1,4)$
in this basis. In particular its denominator is $-5+4\cdot2$,
and its displacement from $2/5$ is $4/(5\cdot3)$.
The same two entries determine both quantities in general.

Complete a primitive column $(a,b)^{\mathsf T}$ with $a>0$
to the unique basis
\begin{equation}\label{basis}
 G=\begin{pmatrix}a&c\\b&d\end{pmatrix},\qquad
 ad-bc=1,\quad 0\le c<a,\qquad t=c/a.
\end{equation}
For an integer column $v=(s,h)^{\mathsf T}$,
\begin{equation}\label{strip}
     Gv=(s+th)(a,b)^{\mathsf T}+(0,h/a)^{\mathsf T}.
\end{equation}
For a cluster of fractions, take $a$ to be a largest denominator.
All the other denominators have the form $a(s+th)$ with
$0<s+th\le1$. The displacement from $b/a$ is $h/(a^2(s+th))$.
Thus displacements of order $1/N_Q$ require $h=O(\log Q)$.
For lattice directions we will also obtain constraints
$|s+th|\ll1$, $|h|\ll H$ for a suitable $H$. They put all
the columns in a common strip.

\subsection{Simultaneous local tests}\label{sec:average}
Let $\mathbf v=(v_1,\ldots,v_k)$ be primitive integer columns,
$v_1=(1,0)^{\mathsf T}$, with all pairwise determinants nonzero.
For squarefree $n$ write $\Gamma_n=\SL(\ZZ/n\ZZ)$, with
$\Gamma_1$ trivial. Its order is
$n^3\prod_{p\mid n}(1-p^{-2})$. Define
\begin{equation}\label{prob}
   P_p(\mathbf v)=\frac{\#\{g\in\Gamma_p:
           [gv_i]\notin\Omega_p\ \text{for every }i\}}{|\Gamma_p|},
       \qquad P(\mathbf v)=\prod_{p\le z}P_p(\mathbf v).
\end{equation}
For prime denominators the excluded line will be the line of
vectors with zero first coordinate. The more general formulation
will be needed for Theorem~\ref{main}.
For primitive columns with distinct directions put
\[
  \Delta_{ij}=\det(v_i,v_j),\qquad
  \SSS_z(\mathbf v)=\frac{P(\mathbf v)}{V^k}.
\]
The quotient compares simultaneous survival to independent
survival. For example, at a prime divisor of $\Delta_{ij}$,
the two corresponding directions are tested only once.
We first bound the cumulative cost of these coincidences.

\begin{lemma}[Determinants in a strip]\label{divisor}
Fix $C_0\ge1$ and $D_0>0$. For $H\ge1$ and $0\le t\le1$ let
\[
 \mathcal U=\{(s,h)\in\ZZ^2:(s,h)=1,\
              |h|\le C_0 H,\ |s+th|\le C_0\}.
\]
Put $W_P(n)=\prod_{p\mid n,\ p>P}(1+D_0/p)$ for $n\ne0$.
For any $v\in\mathcal U$, any $P\ge1$ and any fixed $b\ge1$,
\begin{equation}\label{div}
 \frac1H\sum_{\substack{v'\in\mathcal U\\ \det(v,v')\ne0}}
       \big(W_P(\det(v,v'))^b-1\big)
        \ll_{b,C_0,D_0} P^{-1}.
\end{equation}
\end{lemma}
\begin{proof}
For $v=(s,h)$ set $\lambda=s+th$ and
$J=\max(|h|/H,|\lambda|)>0$. For $v'=(s',h')$ in the strip
\[
       |\det(v,v')|=|\lambda h'-h(s'+th')|\le2C_0 HJ.
\]
For each nonzero value the solutions, if any, differ by
integer multiples of $v$ since $v$ is primitive. The restrictions
on $h'$ and $s'+th'$ allow at most $1+2C_0/J$ solutions.
The short range of the determinants thus compensates for high
multiplicity when $J$ is small.

For every $U>0$ expansion over squarefree divisors gives
\[
  \sum_{1\le n\le U}\big(W_P(n)^b-1\big)
   \le U\left(\prod_{p>P}(1+C_{b,D_0}/p^2)-1\right)
   \ll_{b,D_0} U/P .
\]
Taking $U=2C_0 HJ$ and using $J\le C_0$ proves \eqref{div}.
\end{proof}

For $v_i=(s_i,h_i)^{\mathsf T}$, $2\le i\le k$, set
$\eta_i=h_i/H$, $\lambda_i=s_i+t h_i$. Denote the resulting
tuples by $\bs\eta,\bs\lambda$. A star on the sum below requires
that all the columns, including $v_1=(1,0)^{\mathsf T}$,
be primitive and pairwise nonparallel.

\begin{proposition}[Average joint survival]\label{average}
Let $f$ be bounded, Borel and Riemann integrable with compact support on
$[0,1]\times\RR^{2(k-1)}$. As $H\to\infty$ and $z\to\infty$,
\begin{equation}\label{avg}
 \frac{1}{H^{k-1}}\int_0^1\sum_{v_2,\ldots,v_k}^{*}
    f(t,\bs\eta,\bs\lambda)\SSS_z(\mathbf v)\,dt
 \ \longrightarrow\
 \frac{1}{\zeta(2)^{k-1}}\int f(t,\bs\eta,\bs\lambda)
                         \,dt\,d\bs\eta\,d\bs\lambda .
\end{equation}
The result is uniform over the choices of $\Omega_p$ for fixed
$A$. For arbitrary $H\ge1$, $z\ge2$, the left side with $|f|$
is bounded in terms of $A,k$, the support and the supremum norm.
\end{proposition}

\begin{proof}
The assertion for $k=1$ is immediate. In the other cases put
the support in strips as in Lemma~\ref{divisor}.

\smallskip\noindent
\emph{Large prime divisors.}
The group $\Gamma_p$ acts transitively on ordered pairs of
distinct projective points. Indeed one can scale the columns of
any basis over $\FF_p$ to give determinant one. If
$p\nmid\prod_{i<j}\Delta_{ij}$, the probability that a given pair
both fail is $|\Omega_p|(|\Omega_p|-1)/(p(p+1))$. The first
two inclusion-exclusion bounds therefore imply
\[
          P_p(\mathbf v)=1-k\frac{|\Omega_p|}{p+1}
                                +O_{A,k}(p^{-2}).
\]
At a prime dividing a determinant the union bound still applies.
Thus for all sufficiently large $p$,
\begin{equation}\label{local}
 \left|\frac{P_p(\mathbf v)}{\alpha_p^k}-1\right|
 \le C_{A,k}\left(\frac1{p^2}
               +\sum_{i<j}\frac{\ind_{p\mid\Delta_{ij}}}{p}\right).
\end{equation}

Use $W_P$ with a sufficiently large $D_0=D_0(A,k)$.
For fixed $t$ give the starred lists in the strips mass
$H^{1-k}$ each. This is a measure of bounded total mass, since
$\#\mathcal U\ll H$. Every fixed positive moment of
$W_1(\Delta_{ij})$ is bounded for this measure, by
Lemma~\ref{divisor}, summing first over $v_j$ with $i<j$.
The same lemma bounds the integral of
$W_P(\Delta_{ij})^b-1$ by $O_b(1/P)$ for $b\ge1$.
All constants here may depend on $A,k,C_0$.
By \eqref{local}, $\SSS_z$ is bounded by a constant times
$\prod_{i<j}W_1(\Delta_{ij})$. It has bounded moments by
H\"older's inequality, also for small primes since $\alpha_p>0$.
For sufficiently large $P\le z$ the product of the normalized
factors beyond $P$ differs from one by at most
\[
            \exp(C_{A,k}/P)\prod_{i<j}W_P(\Delta_{ij})-1.
\]
This bound tends to zero in mean square, uniformly in $t$.
Indeed apply H\"older to the product of squares and use
$\int (W_P^b-1)\ll_b1/P$, or expand the difference by
telescoping. Multiplication by $\SSS_P$ and Cauchy--Schwarz
show that truncating at $P$ gives a uniformly small error
in \eqref{avg}. This proves the boundedness assertion as well.
For example, with $b_0=\binom{k}{2}$ and $\mu$ the measure on
lists, H\"older gives
\[
 \int\prod_{i<j}W_P(\Delta_{ij})^2\,d\mu
 \le \prod_{i<j}\left(\mu(1)+O_{A,k,C_0}(P^{-1})\right)^{1/b_0}
 \le \mu(1)+O_{A,k,C_0}(P^{-1}).
\]
Since each factor is at least one, the squared difference of the
product from one has integral $O_{A,k,C_0}(P^{-1})$.

\smallskip\noindent
\emph{Fixed primes.}
Fix $P$ and extend $\SSS_P$ to all integer columns by setting
a local factor to zero when a column vanishes modulo that prime.
We can now remove the starred conditions with a controlled error.
Keep $h_i\ne0$ for the moment. For $h\ne0$ divisible by $p$,
\[
  \int_0^1 \#\{s\equiv0\bmod p:|s+t h|\le C_0\}\,dt
      =2C_0/p .
\]
This follows by integrating over $|h|/p$ full periods. Hence
the unweighted normalized mass of columns with a common prime
divisor of $s,h$ greater than $P$ is $\ll\sum_{p>P}p^{-2}\ll P^{-1}$.
The other columns have bounded normalized mass for each $t$.
Since $\SSS_P\ll_{A,k}(\log(2P))^{Ak}$ by Mertens' bound,
the cost of dropping primitivity tends to zero as $P\to\infty$.
Columns with $h=0$ have mass $O(1/H)$ and may now be included.

To treat nonparallelism and evaluate the truncated product,
let $m=\prod_{p\le P}p$. For irrational $t$ the empirical measure
of $(h/H,s+th)$, with weight $1/H$ and $(s,h)$ in a fixed
residue class modulo $m$, converges on bounded boxes to
$m^{-2}\,d\eta\,d\lambda$. In fact, restrict $h/H$ to an interval
and write $h=h_0+mj$. The allowed values of the second coordinate
are $s_0+t h_0+m(tj+\ZZ)$. The sequence $tj\bmod1$ is uniformly
distributed, so a second interval of length $l$ contributes
$l/m$ on average. Taking products gives the same assertion for
the free columns jointly. Integration in $t$ follows for boxes
by dominated convergence and for Riemann integrable tests by
upper and lower step functions. The condition $\Delta_{ij}=0$
has limiting measure zero since it lies on the hypersurface
$\lambda_i\eta_j-\lambda_j\eta_i=0$ (take
$\lambda_1=1,\eta_1=0$). Thus dropping nonparallelism has
vanishing cost as $H\to\infty$ for fixed $P$.

It remains to average over the finitely many residues.
For uniform $g\in\Gamma_p$, the anchor $gv_1$ passes with
probability $\alpha_p$. Conditional on $g$, independent uniform
free columns modulo $p$ remain independent uniform vectors under
$g$. Each passes with probability $(1-p^{-2})\alpha_p$, since
zero is excluded. The mean of $P_p/\alpha_p^k$ is therefore
$(1-p^{-2})^{k-1}$. The Chinese remainder theorem gives
$\prod_{p\le P}(1-p^{-2})^{k-1}$. There are only finitely many
choices for the excluded sets below $P$. Taking $H\to\infty$
first and then $P\to\infty$ proves the proposition.
\end{proof}

For primitive lists we may extend any cutoff by taking all
additional $\Omega_p$ empty. The convergence in
Proposition~\ref{average} therefore applies also to bounded $z$
as $H\to\infty$.
\section{Prime denominators}\label{sec:primefr}

\subsection{Counting the linear forms uniformly}

We need to count prime values of a growing collection of systems
of linear forms. The number of forms is fixed, but their coefficients
can grow like $\log Q$. We give the deduction from Gowers uniformity
because the error constant in \cite[Theorem 5]{Leng} is stated with
dependence on a bound for the coefficients.

Write $L_i(a,c)=s_i a+h_i c$ and fix a modulus $m$ and units
$\rho_i\bmod m$. Put
\begin{align}
 b_p(\mathbf v)
 &=\left(\frac p{p-1}\right)^k
    \PP_{a,c\bmod p}(L_i(a,c)\ne0\bmod p\ \forall i), \notag\\
 b_{m,\bs\rho}(\mathbf v)
 &=\left(\frac m{\varphi(m)}\right)^k
   \PP_{a,c\bmod m}(L_i(a,c)=\rho_i\bmod m\ \forall i)
                      \prod_{p\nmid m}b_p(\mathbf v). \label{prprod}
\end{align}
The probability is for a uniform pair of residues. Empty congruence
conditions at $m=1$ give the unrestricted series. Away from divisors
of the pairwise determinants, $b_p=1+O_k(p^{-2})$, since the zero
sets are $k$ distinct lines. Thus the product converges.

\begin{lemma}\label{gowers}
For primitive, pairwise nonparallel columns with
$|s_i|,|h_i|\le(\log Q)^2$ and $k\ge2$, let $\mathcal D$
be a region in $[0,Q]^2$ on which $1\le L_i\le Q$.
Allow $O_k(1)$ boundary pieces, each a line segment or an arc of
$L_iL_j=b$ for a real $b$ and $i\ne j$. For every fixed $J>0$,
\begin{equation}\label{linear}
 \sum_{\substack{(a,c)\in\ZZ^2\cap\mathcal D\\
                  L_i(a,c)\equiv\rho_i\bmod m\ \forall i}}
       \prod_i\Lambda(L_i(a,c))
  =|\mathcal D|\,b_{m,\bs\rho}(\mathbf v)
                  +O_{k,m,J}(Q^2(\log Q)^{-J}).
\end{equation}
The error is uniform in the region, its endpoint conventions
and the columns. Here $|\mathcal D|$ denotes area.
\end{lemma}

\begin{proof}
Write $w=\exp((\log Q)^{1/10})$ and
$\Lambda_w(n)=\prod_{p<w}\big((1-1/p)^{-1}\ind_{p\nmid n}\big)$,
with $\Lambda$ denoting the von Mangoldt function. For each fixed
$d\ge2$ and $E>0$ we use
\begin{equation}\label{uniform}
       \|\Lambda-\Lambda_w\|_{U^d[Q]}\ll_{d,E}(\log Q)^{-E}.
\end{equation}
Indeed, Leng \cite[Theorem 7]{Leng} gives a bound
$\exp(-(\log Q)^{c_d})$ for the difference from the
Siegel-corrected model. By \cite[Theorem 2.5]{TT} the correction
has norm $O_d(q_0^{-c'_d})$ if an exceptional conductor $q_0$
exists. The corresponding real zero satisfies
$1-\beta\ll(\log Q)^{-1/10}$. Siegel's bound
$1-\beta\gg_\nu q_0^{-\nu}$ for every $\nu>0$ gives
\eqref{uniform}, with ineffective constants. We use the norm on
an interval normalized by the norm of its indicator.

Extend both functions by zero off $[1,Q]$. For a rectangle inside
$[0,Q]^2$ take a prime $P\asymp_k Q(\log Q)^2$ larger than
$10kQ(\log Q)^2$. Work over $\FF_P$ using zero extensions to
that group. The forms on the rectangle cannot wrap into $[1,Q]$
from outside it, and their pairwise determinants are nonzero
modulo $P$. For the difference $g$ of the extensions,
$\|g\|_{U^d(\FF_P)}\le\|\Lambda-\Lambda_w\|_{U^d[Q]}$.
Indeed a cube with all its vertices in $[1,Q]$ lifts to an
integer cube since every two-dimensional face relation lifts
exactly. Each alternating face sum has magnitude below $2Q<P$,
so divisibility by $P$ forces it to vanish. The base vertex and
its $d$ neighbours then determine the lifted cube. Dividing the
group norm by $\|\ind_{[1,Q]}\|_{U^d(\FF_P)}\le1$ gives the
interval norm. This step is effective. The ineffectivity above
enters through the lower bound for $1-\beta$.

Separate the acceptable residue pairs modulo $m$. Each coordinate
cutoff is the indicator of an arithmetic progression and the
sum of the absolute values of its normalized Fourier coefficients
is $O(\log P)$ by the geometric series bound. After expansion,
each additive character of $(a,c)$ is a product of characters
of $L_1,L_2$. For each term replace one factor at a time.
The normalized average with $g(L_i)$ in one position is bounded by
\[
             O_k((\log Q)^{k-1})\|g\|_{U^k(\FF_P)}.
\]
To see this, divide the other functions by their supremum
bounds. For each $j\ne i$, average translations in a nonzero
direction in $\ker L_j$, then apply Cauchy--Schwarz in the
base variables and the previous increments. This removes the
$j$th function and differences the others. After $k-1$ steps
the increments of $L_i$ are independent uniform field elements,
since $L_i$ is nonzero on each of those directions. Taking the
$2^{k-1}$th root gives the $U^{k-1}$ seminorm of the possibly
modulated $g$. Monotonicity and invariance of $U^k$ under linear
modulation give the stated bound, including $k=2$.

The total loss from summing frequencies, residue classes and
unnormalizing by $P^2$ is at most $O_{k,m}(Q^2(\log Q)^{k+5})$
times the right side of \eqref{uniform}. Partition the
square into $J_0^2$ equal boxes, with
$J_0=\lceil(\log Q)^{J+k+3}\rceil$. Its boundary meets
$O_k(J_0)$ boxes containing altogether $O_k(Q^2/J_0)$ points.
Indeed for $b\ne0$ the two independent forms give coordinates
in which the curve is $(x,b/x)$. Each original coordinate is
of the form $ux+v/x$, monotone on a bounded number of intervals.
Each common monotone piece crosses at most $2J_0$ grid lines.
For $b=0$ we have lines. Thus the boundary cost is acceptable
by the pointwise $O(\log Q)$ bounds. Taking
$E=3J+3k+12$ pays for all boxes and proves the replacement.

It remains to count the model. For $p<w$, $p\nmid m$, the chance
of any zero modulo $p$ is $g_p\le k/p$. Apply Bonferroni's two
bounds to the number of failed primes, stopping at the even
integer $2\lfloor(\log Q)^{1/3}\rfloor$ and the next odd integer.
The indices $n$ in the expansions are squarefree and at most
$w^{2\lfloor(\log Q)^{1/3}\rfloor+1}=Q^{o(1)}$. In a residue class
modulo $mn$ the count equals $|\mathcal D|/(mn)^2+O_k(Q/(mn)+1)$,
by covering the boundary with squares of side $mn$. Summed over
all classes and indices the error is $Q^{1+o(1)}$. In the independent
model given by the Chinese remainder theorem the two bounds differ
by at most $(\sum g_p)^j/j!$ at the odd order $j$. This saves
every logarithmic power since $\sum g_p\ll_k\log\log Q$.
The normalizing factors of $\Lambda_w$ cost $O_k((\log w)^k)$.
This gives \eqref{prprod} up to $w$. All determinants have
absolute value below $w$ for large $Q$, so the remaining product
is $1+O_k(1/w)$. The truncated product is $O_k((\log w)^k)$.
This proves \eqref{linear}.
\end{proof}
\subsection{A quantitative average of the local factors}\label{sec:quant}

We need an error estimate in the strip average when the
denominators are prime. Two features help. We can average over the
slope $t$, and the local prime conditions already exclude every
column with a common divisor. We exploit the second feature
before truncating the product.

Write $n=k-1$, let $K\ge1$ be a real parameter and put
\[
    \eta_i=h_i/K,\qquad \lambda_i=s_i+t h_i,\qquad
    v_i=(s_i,h_i)^{\mathsf T}\quad (2\le i\le k).
\]
The first column stays equal to $(1,0)^{\mathsf T}$. Fix $C\ge1$.
Let $E$ be a Borel subset of the product of $n$ copies of
$[-C,C]\times(0,1]$ in coordinates $(\eta,\lambda)$.
Suppose that after fixing the other columns, each section
is empty or is cut out by
\[
        \lambda\in J,\qquad a\lambda\le\eta\le b\lambda ,
        \qquad |a|,|b|\le C ,
\]
where $J$ is an interval and either endpoint of any inequality
may be excluded. The interval and the slopes may depend on the
other columns. This allows the reference fraction to differ
from the fraction with largest denominator.

\begin{lemma}\label{sing}
Uniformly for such $E$ and prescribed unit residues,
\begin{equation}\label{avgquant}
 K^{-n}\int_0^1\sum_{v_2,\ldots,v_k}^{*}
   \ind_E(\bs\eta,\bs\lambda)\, b_{m,\bs\rho}(\mathbf v)\,dt
    =\frac{|E|}{\varphi(m)^k}+O_{k,m,C}(K^{-d_k}).
\end{equation}
Here $|E|$ is ordinary volume, and the star has the meaning
in Proposition~\ref{average}.
\end{lemma}

\begin{proof}
We may take $K$ sufficiently large. All implied constants below
may depend on $k,m,C$.

\paragraph{Counting one column in a residue class.}
For an integer $1\le l\le K$ and a specified class of $(h,s)$ modulo
$l$, give each corresponding point $(h/K,s+th)$ in the strip
mass $1/K$. Denote the resulting measure by $\nu_t$.
For rectangles $R$ in the strip we claim
\begin{equation}\label{disc}
 \int_0^1\sup_R\left|\nu_t(R)-|R|/l^2\right|\,dt
                \ll K^{-1}\log^2(2K).
\end{equation}
Indeed the first interval selects consecutive indices $j$ in
$h=h_0+lj$, with $0\le h_0<l$. For each such index the
second interval tests $jt+(s_0+th_0)/l$ modulo one against
an interval of length equal to its width divided by $l$.
The number of indices differs from its predicted length by
$O(1)$. The convention $0<\lambda\le1$ gives at most one
choice of $s$ for each $h$.

Here are details of the discrepancy estimate. Enlarge or shrink
the test interval on the circle at each end by $1/K$, using the
whole circle or the empty set if necessary. Convolve with the
uniform probability on $[-1/K,1/K]$. The resulting functions
bound the interval indicator from above and below, with
integral error $O(1/K)$. Their Fourier coefficients at nonzero
frequency $j'$ are
$O(\min(1/|j'|,K/|j'|^2))$ by direct integration. Over any
consecutive block of the indices $j$, the geometric sum at this
frequency has modulus
$\ll_C\min(K,\|j't\|_{\TT}^{-1})$, where $\|x\|_{\TT}$ denotes
distance to the nearest integer. Its integral bound is
$O_C(\log(2K))$ uniformly in $j'\ne0$. These majorants hold
simultaneously for all intervals, starting indices and shifts.
Summing the absolutely convergent series and dividing by $K$
gives \eqref{disc}.

Divide the $\lambda$ interval of a section into at most
$\lceil\sqrt K\rceil$ equal pieces. Upper and lower rectangles
differ in total area by $O_C(K^{-1/2})$ since both slopes
are bounded. Thus the integrated supremum of the error for
sections is $O_C(K^{-1/2}\log^2(2K))$. The mass of each column
measure is bounded independently of $t$ and $l$. Replacing
one measure at a time, with the others fixed at that $t$,
shows that the same bound, up to a factor depending on $k,C$,
holds for any specified list of residue classes. The main term
is $|E|/l^{2n}$.

\paragraph{Parallel columns.}
Consider first all integer lists, with mass $K^{-n}dt$ per
list. Those with a zero determinant have total mass
$O_C(\log^2(2K)/K)$, with the constant also depending on $k$.
Indeed an $h_i=0$ costs $O(1/K)$. For $0<|h|\le CK$, fix
$v=(s,h)$ and let $g=\gcd(s,h)$. A parallel column is a
multiple of $v/g$, with at most $O_C(Kg/|h|)$ possibilities.
For each positive $d\mid h$, integration in $t$ gives
\[
    \int_0^1 \sum_{d\mid s}\ind_{\{0<s+th\le1\}}\,dt=1/d .
\]
This follows by traversing $|h|/d$ periods. Using
$g=\sum_{d\mid g}\varphi(d)$, the integrated sum of $g$ over
$s$ is at most the number of divisors of $|h|$.
Summing over $h$ proves the claimed bound, since
$\sum_{ab\le CK}(ab)^{-1}\ll_C\log^2(2K)$.

\paragraph{Removing the tail of the product.}
Extend the probability formulas for $b_p$ and $b_{m,\bs\rho}$
to all columns. Write $B_m$ for the factor at $m$ in
\eqref{prprod}, including its normalization. On lists with
nonzero determinants the full product vanishes if any column is
imprimitive. Indeed a prime dividing both entries forces the
corresponding linear form to vanish modulo that prime. This also
kills $B_m$ if the prime divides $m$. Thus we may sum over
all nonparallel lists. Put
\[
    \Delta=\prod_{i<j}|\det(v_i,v_j)|,\qquad
    b'_d=\prod_{p\mid d}(b_p-1)
      \quad(d\text{ squarefree},\ (d,m)=1).
\]
Then $b_{m,\bs\rho}=B_m\sum_d b'_d$ by absolute convergence.
When $p\nmid\Delta$, the $k$ lines of zeros are distinct
and $b_p=1+O_k(p^{-2})$. If $p\mid\Delta$ but no column
vanishes, the union bound gives $b_p=1+O_k(p^{-1})$.
Otherwise $b_p=0$.

Take $\theta=1/(2n)$. For any $\xi>0$ these bounds imply
\begin{equation}\label{tailrank}
 \sum_{d>D}|b'_d|\le D^{-\theta}
       \prod_{p\nmid m}(1+p^\theta|b_p-1|)
 \ll_\xi D^{-\theta} K^\xi
          \prod_{i=2}^k \gcd(s_i,h_i)^\theta .
\end{equation}
Indeed outside $\Delta$ the product converges uniformly.
For primes dividing $\Delta$ at which a column vanishes, extract
$p^\theta$ first. All remaining factors at divisors of $\Delta$
are bounded by a constant depending only on $k$. Their product
is $O_\xi(K^\xi)$ since $\Delta\ll_{C,k}K^{O_k(1)}$ and
$A^{\omega(d)}\ll_{A,\delta} d^\delta$ for any fixed $A>1$,
$\delta>0$, where $\omega$ counts distinct prime factors.

The last product in \eqref{tailrank} has bounded integral
against the normalized list measure. By H\"older with $n$
factors it suffices to bound the mean of $g^{1/2}$ in one
column, since the others have bounded mass at each $t$.
For $h\ne0$, use $g^{1/2}\le\sum_{d\mid g}\sqrt d$ and the
period calculation above. The resulting mean is at most
\[
       \frac1K\sum_{d\le CK}\sqrt d\,\frac{2CK}{d}\,\frac1d
             \ll_C 1 .
\]
Thus \eqref{tailrank} holds on average without the gcd factors.

\paragraph{Averaging the finite part.}
Take $D=K^{1/8}$. For $d\le D$ we have $|B_m b'_d|\ll_{k,m}1$
even on parallel lists. Indeed $0\le b_p\le(1-1/p)^{-k}$
so $|b_p-1|\le1$ for all sufficiently large $p$.
Restore parallel lists in each finite term. The weight depends
only on the residues modulo $l=md$. Summing the one-column
estimate over the $l^{2n}$ classes directly would lose too much.
Instead, on the full strip let $\nu_{t,c}$ run over the $l^2$
measures for a single column. In a replacement of one column,
sum the absolute errors over its $l^2$ classes. For every other
column the sum of the masses over its classes is bounded,
both for counting and for volume. The integrated supremum in
\eqref{disc} and its section version therefore give total error
\[
   \ll \big(D^3 K^{-1/2}+D/K\big)\log^2(2K)
\]
over $d\le D$, including restoration of parallel lists.

For the main term average the weight over the residues.
At $p\nmid m$ the first form requires a nonzero first row
entry $a$. Conditional on such a row, each other scalar
product with an independent uniform column is uniform.
Thus the mean of $b_p$ is one. At $m$ the first entry
must equal $\rho_1$, a unit, and then each other prescribed
value has probability $1/m$. The mean of $B_m$ is
$\varphi(m)^{-k}$. By the Chinese remainder theorem all
terms with $d>1$ have zero mean. The term $d=1$ gives exactly
the claimed main term. In \eqref{tailrank} choose
$\xi=1/(64n)$. The tail is then $O(K^{-3/(64n)})$ and the
box error is $O(K^{-1/8}\log^2(2K))$. Both are
$O(K^{-1/(32n)})$. For example, three fractions give $n=2$,
a tail exponent $3/128$ and the stated saving $1/64$.
\end{proof}

\subsection{Counting fractions at several scales}

Allow the distance window to vary. For $H^{-1}\le L\le H$
set $K=LH$ and count tuples as in \eqref{boxrate} on the whole
circle, dividing every recorded distance by $L$. Write $F_L$
for the resulting test on the original records, so the distance
intervals in $F_L$ have been dilated by $L$. We prove
\begin{equation}\label{fcirc}
  L^{1-k} C^{\TT}_{k,Q}(F_L)
        = |F|+O_{k,m,B}(K^{-d_k}) .
\end{equation}
This includes a uniform upper bound when $K$ stays bounded.
For $k=1$ the prime number theorem in fixed progressions and
partial summation give the ordinary mark count with error
$O_m(1/\log Q)$, uniformly in the interval of squared marks.
Indeed $\sum_{p\le y,\ p\equiv\rho\bmod m}(p-1)$ differs
from $y^2/(2\varphi(m)\log Q)$ by $O_m(Q^2/\log^2 Q)$
uniformly for $0\le y\le Q$, by partial summation above
$\sqrt Q$ and a trivial bound below it.

Let $k\ge2$. We can prescribe one unit residue for each
denominator and sum at the end. Any fixed prime divisor of $m$
is too small to be in a cluster, by the separation bound.
The largest denominator $a$ is unique since two fractions with
the same denominator differ by at least $1/Q$ and the windows
have width $O_B(H/N_Q)=o(1/Q)$. No cluster wraps across zero
since all fractions have distance at least $1/Q$ from zero.

Split the lists by the position of $a$ and relabel so that
$b/a$ is first. Complete its column to \eqref{basis}.
As $b$ runs through $1,\ldots,a-1$ for a prime $a$, $c$ runs
through the same set bijectively by $bc\equiv-1\bmod a$.
Write $r=a/Q$, $t=c/a$ and retain the notation of
Lemma~\ref{sing}. For $(q_i,b_i)^{\mathsf T}=Gv_i$,
\begin{equation}\label{fmap}
 q_i=a\lambda_i,\qquad u_i=r^2\lambda_i^2,\qquad
 g_i=\frac{N_Q}{L}\left(\frac{b_i}{q_i}-\frac ba\right)
           =\frac{\eta_i}{r^2\lambda_i},
 \qquad \lambda_1=1,\quad g_1=0 .
\end{equation}
Conversely, with prime $q_i\le a$, a starred list satisfying
these displacement bounds gives reduced fractions in $(0,1)$.
Indeed $G$ preserves primitivity and the anchor is at least
$1/Q$ from the endpoints. Each $q_i\gg_B Q/K$ by separation
from any other entry of the cluster. Since $|g_i|\le2B$,
we have $|h_i|\le2BK$, $0<\lambda_i\le1$ and $|s_i|\ll_B K$.

\paragraph{Applying the prime count.}
Temporarily weight each tuple by
$\prod_i\Lambda(q_i)/(N_Q L^{k-1}(\log Q)^k)$.
Sum over all integer $0<c<a\le Q$ and starred lists with
$1\le q_i\le a$ and the specified residues, imposing the test
through \eqref{fmap}. No coprimality condition on $a,c$ is
needed at this step. For each fixed list the boundaries in
$(a,c)$ are lines or curves $q_i q_j=\text{constant}$.
In fact a displacement between any two entries is a fixed
determinant times $N_Q/(Lq_iq_j)$, and the mark restrictions
just cut out intervals for $q_i$.

These are exactly the boundaries allowed in Lemma~\ref{gowers}.
We can allow
coefficients bounded by a fixed multiple of $(\log Q)^2$
by increasing the constant in the auxiliary prime $P$.
There are $O_{k,B}(K^{2(k-1)})$ lists, so taking $J=10k+10$
in \eqref{linear} gives total normalized error $O_{k,m,B}(H^{-2})$.
Replacing $q_i\ge1$ by $q_i>0$ in the area term costs
$O_k(Q)$ in area per list, since each form has a nonzero
integer coefficient. This too is negligible by the bound for
the singular series in Lemma~\ref{gowers}.

\paragraph{Computing the volume.}
Use $da\,dc=Q^2r\,dr\,dt$. At fixed $r$ the remaining tests
define a set $E_r$ of the kind in Lemma~\ref{sing}. To see this,
let $j$ denote the original starting position after relabeling.
The distances in the box are $g_i-g_j$ for $i\ne j$.
With all but one free column fixed, these conditions cut out
an interval for the remaining $g_i$, even if that column is
$j$. Intersect with $[-2B,2B]$ and use \eqref{fmap}.
The mark restricts $\lambda_i$ to an interval. The resulting
slopes are bounded by $2B$. This verifies the section condition
without a loss near small denominators.

Apply \eqref{avgquant} and integrate against $r\,dr$. The
normalizing factor is
\[
 \frac{Q^2K^{k-1}}{N_Q L^{k-1}(\log Q)^k}
       =\left(\frac H{\log Q}\right)^k
       =2^k+O_k(H^{-1}).
\]
For each free column at fixed $r$, and for the anchor,
\[
   d\lambda_i\,d\eta_i=\tfrac12\,du_i\,dg_i,\qquad
   r\,dr=\tfrac12\,du_1 .
\]
The $k$ factors of $1/2$ cancel $2^k$. Changing the reference
point back has determinant of absolute value one in the
displacements. The pieces for the different largest marks
partition the box up to null sets, giving $|F|$ in all.

Finally, a proper prime power in any one position puts
$(a,c)$ on one of $O(\sqrt Q\log Q)$ lines per list, each
with $O(Q)$ points. This costs $o(H^{-2})$ after normalization.
For the remaining prime tuples $q_i\gg_B Q/K$, so replacing
each $\log q_i/\log Q$ by one costs $O_{k,B}(\log(2H)/H)$
in relative error. The normalized weighted sum is bounded
by what we just proved and $K\le H^2$. This proves
\eqref{fcirc}.

We will also use \eqref{fcirc} when the $k-1$ recorded
distances are measured along any fixed tree on the $k$ labels.
A tree here connects all labels without cycles. In a cluster
we may lift all the points consistently to the real line, since
the span along any path is at most $(k-1)BL/N_Q=o(1/Q)$.
Every distance from the largest denominator then has modulus
at most $(k-1)B$ after scaling. With all other columns fixed,
the edges incident to the varying column still impose an
intersection of intervals on its $g_i$. The proof for $E_r$
therefore applies with a larger fixed $C$. The map from
displacements about the largest denominator to the tree
differences has determinant of absolute value one, as is
seen by removing leaves one at a time. This proves the extension.

\subsection{A closer look at the first gap}

For $0<s\le1$ let $A$ count the other fractions in the
clockwise interval of length $s/N_Q$ from a uniformly chosen
fraction. Then $\PP(G_Q\le s)=\PP(A\ge1)$ and
\[
  0\le\EE A-\PP(A\ge1)\le\tfrac12\EE A(A-1).
\]
Take $k=3$ and $L=\max(s,1/H)$ in \eqref{fcirc}. It gives
$\EE A(A-1)\ll L^2$. The mean has the exact expression
\begin{equation}\label{floor}
 \EE A=\frac1{N_Q}\sum_{\substack{p,q\le Q\ {\rm prime}\\p\ne q}}
                       \left\lfloor\frac{s p q}{N_Q}\right\rfloor
\end{equation}
for all large $Q$. Indeed for distinct primes $p,q$ each positive
integer $h\le spq/N_Q$ is smaller than $\min(p,q)$.
The equation $p b-q a=h$ determines $a$ uniquely modulo $p$
and then $b$ uniquely. With $1\le a<p$ one has $0<b<q$.
Equal denominators and wraparound are excluded by separation.
Removing the floors costs $O(\pi(Q)^2/N_Q)=O(1/H)$.
Since $\sum_{p\le Q}p=N_Q+\pi(Q)$, subtracting the diagonal
gives $\EE A=s+O(1/H)$. This proves \eqref{shortgap}.

Put $s=x/H$ with $1\le x\le H$. Each determinant $h\le x$ in
\eqref{floor} contributes once per prime pair with $pq/Q^2\ge h/x$.
The prime number theorem gives discrepancy $O(1/\log Q)$ for $p/Q$
on all intervals. Use it in each coordinate, since each section is
an interval. Omitting $p=q$ costs $O(1/\pi(Q))$ in probability.
For $0<u\le1$ the area where the product is at least $u$ is
$g(u)=\int_u^1(1-u/v)\,dv=1-u+u\log u$. Since
$H\pi(Q)^2/N_Q=4+O(1/H)$, this gives
\[
 H\EE A=4\sum_{1\le h\le x}g(h/x)+O(x/H).
\]
The earlier multiple-hit bound proves \eqref{edgegap} for fixed $x$.
For $0<x<1$ there are no hits.

\paragraph{The first correction.}
Extend $g$ by $g(0)=1$ and zero beyond one. Its integral is $1/4$.
On a mesh of width $1/x$ the trapezoidal error on the first cell
is $1/(4x^2)$ by direct integration. On the remaining cells it is
at most $(8x^2)^{-1}\int_{1/x}^1du/u$, by the linear interpolation
error formula, since $g'(1)=0$. Including the half-weight at zero
therefore gives
\[
 H\EE A=x-2+O(\log(2x)/x+x/H).
\]
To pass from pairs to actual gaps, retain the second term of
inclusion--exclusion. By \eqref{fcirc} at $L=s$ with three and
four points, $\EE A(A-1)=s^2(1+O(x^{-1/64}))$ and
$\EE A(A-1)(A-2)\ll s^3$. The third term bounds the remainder.
Subtracting $1-e^{-s}=s-s^2/2+O(s^3)$ gives, uniformly,
\[
 H\{\PP(G_Q\le x/H)-(1-e^{-x/H})\}
 =-2+O\left(\frac{\log(2x)}x+\frac{x^{127/64}}H+\frac{x^3}{H^2}\right).
\]
This proves the claimed correction. The constant comes entirely
from the missing determinant zero.

For clarity, a finite approximation also follows at the usual
gap scale. Fix $J\ge1$ and $0<s\le B$. The two Bonferroni
bounds for $\PP(A=0)$ of orders $J$ and $J+1$, followed by
\eqref{fcirc} at $L=1$, give
\[
 \left|\PP(G_Q>s)-e^{-s}\right|
 \le \frac{s^{J+1}}{(J+1)!}+O_{J,B}(H^{-d_{J+2}}).
\]
Indeed the two limiting polynomials bracket $e^{-s}$ and their
difference is the displayed first term. The constants depend
on $J$, which must stay fixed in this estimate.

\section{Counting bases in an angular sector}\label{sec:sector}

We return to \eqref{size}. Put
\[
 A_I v=(\sqrt{\ell}\,(Bv)_\parallel,(Bv)_\perp/\sqrt{\ell})^{\mathsf T},
 \qquad
 \sigma=\min_{v\in\ZZ^2\setminus\{0\}}|A_Iv|,\qquad
 S=R\sqrt\ell\,\sigma,\quad T=R\sqrt\ell/\sigma .
\]
Here $S$ agrees with \eqref{height}. The lattice has covolume
$D$, so $\sigma\ll_B1$ by Minkowski's theorem. In particular
$S\ll_B T$ and $ST=X\ell$. Choose $U_0\in\SL(\ZZ)$ whose second
column maps to a shortest vector. Such a column is primitive.
Add an integer multiple of it to the first column so the
projection of the first image along the shortest vector has
length at most $\sigma/2$. Its perpendicular component has length
$D/\sigma$. Consequently the matrix
\begin{equation}\label{compact}
      J_X=A_IU_0\begin{pmatrix}\sigma&0\\0&1/\sigma\end{pmatrix}
\end{equation}
has bounded entries and determinant $D$. Both $J_X$ and its
inverse are bounded uniformly over the sectors.

Write a primitive vector as $x=U_0(a,b)^{\mathsf T}$. In the new
coordinates
\begin{equation}\label{sectorcoords}
  y(x)=\left(\frac{(Bx)_\parallel}{R},
             \frac{(Bx)_\perp}{R\ell}\right)^{\mathsf T}
      =J_X(r,w)^{\mathsf T},\qquad r=a/S,\quad w=b/T .
\end{equation}
When $|Bx|\le R$ and $\theta(x)\in I$, we have
$|y(x)|\le1+\pi/2$. Thus $a=O_B(S)$ and $b=O_B(T)$.
The first coordinate has range $O_B(S)$ even when $T$ is much larger. The sieve has to work
uniformly even when $T/S$ is large.

\subsection{Integral bases with prescribed residues}\label{sec:bases}

\begin{lemma}\label{frames}
Let $S\ge2$, $T\gg_B S$, and let $I_1,I_2,K$ be intervals in
$[0,C_0]$, $[-C_0,C_0]$ and $[0,1)$, respectively, for fixed
$C_0\ge1$. For squarefree $m$ and $G_0\in\Gamma_m$, the number
of bases \eqref{basis} with $(r,w,t)\in I_1\times I_2\times K$
and $G\equiv G_0\bmod m$ is
\begin{equation}\label{framecount}
 \frac{ST}{\zeta(2)|\Gamma_m|}|I_1|\,|I_2|\,|K|
        +O_{\eps,B,C_0}(m^2 T S^{1/2+\eps}).
\end{equation}
The estimate is uniform in the intervals and their endpoint conventions.
\end{lemma}
\begin{proof}
Write the entries of $G_0$ as $a_0,c_0,b_0,d_0$ in row order.
Fix $a\equiv a_0\bmod m$ and put
$m_1=(a,m)$, $m_2=m/m_1$, $q=am_1$. We impose
\begin{equation}\label{frameCRT}
 b\equiv b_0\bmod m,\qquad c\equiv c_0\bmod m_2,\qquad
 bc\equiv a d_0-1\bmod q .
\end{equation}
Indeed, $a d_0-1$ is a unit modulo $q$. Modulo $m_1$ the last
congruence forces $c\equiv c_0$ since $b_0$ is a unit there.
It also gives $d\equiv d_0\bmod m_1$ after division by $a$.
Modulo $m_2$ the determinant determines $d$.
This proves the equivalence even when $a$ shares primes with $m$.

For $b\in T I_2$ and $c\in aK$ in their displayed progressions
let $B_j,E_l$ be the sums of $e_q(-jb),e_q(-lc)$, respectively,
where $e_q(x)=\exp(2\pi\ii x/q)$. Completion gives the count
\[
 q^{-2}\sum_{j,l\bmod q}B_j E_l S(j,(a d_0-1)l;q),
 \qquad S(j,l;q)=\sum_{x\bmod q}^{*}e_q(jx+l\bar x).
\]
The frequencies $a\mid j$, $l=0$ together contribute
\[
 \frac{B_0 E_0}{q^2}\frac{m_1\varphi(q)}{\varphi(m_1)}
   =\frac{T|I_2|\,|K|\varphi(a)}{a m_1\varphi(m_1)m_2^2}+O(1+T/a).
\]
In fact summing over $j/a$ enforces $x\equiv b_0\bmod m_1$.
Here $\varphi(q)=m_1\varphi(a)$, $B_0=T|I_2|/m+O(1)$ and
$E_0=a|K|/m_2+O(1)$.

For the other frequencies we use the Weil--Estermann bound
\cite[Corollary 11.12]{IK},
\[
       |S(j,l;q)|\le d(q)q^{1/2}(j,l,q)^{1/2},
\]
where $d(q)$ is the divisor count. The progression for $c$ has
step coprime to $q$. For $e\mid q$ the geometric sum bound gives
$\sum_{l\ne0,\ e\mid l}|E_l|\ll(q/e)\log(2q)$.
Consequently
\[
 \sum_{l\ne0}(l,q)^{1/2}|E_l|\ll qd(q)\log(2q).
\]
For $b$, the absolute transform is periodic modulo $a$ since
$m=m_1m_2$ and $(m_2,a)=1$. The same argument over a period
gives
\[
 \sum_j |B_j|\ll q(1+T/a)\log(2q),\qquad
 \sum_{a\nmid j}(j,q)^{1/2}|B_j|\ll
          m_1^{3/2}a d(a)\log(2a).
\]
The last inequality uses $(j,q)\le m_1(j,a)$.
Separate $l\ne0$ from $l=0,\ a\nmid j$, using $E_0\ll a$ for the
latter. Their total error is $O_{\eps,C_0}(m^2a^{1/2+\eps}(1+T/a))$,
with the case $q=1$ immediate.
In the main term expand $\varphi(a)/a=\sum_{e\mid a}\mu(e)/e$.
Since $m_1=(a_0,m)$, we obtain
\[
 \sum_{\substack{a/S\in I_1\\ a\equiv a_0\bmod m\\a>0}}
          \frac{\varphi(a)}a
 =\frac{S|I_1|}{m\zeta(2)}
    \frac{\prod_{p\mid m_1}(1-1/p)}{\prod_{p\mid m}(1-p^{-2})}
      +O_{C_0}(\log(2S)).
\]
Indeed the congruences on $a$ have density $1/[e,m]$ when
$(e,m)\mid a_0$, and zero otherwise. The rounding cost is
$O(1/e)$ per summand and the tail of the density series beyond
$C_0 S$ is $O(1/S)$. Division by $m_1\varphi(m_1)m_2^2$
gives the coefficient in \eqref{framecount}. The summed completion
error has the stated size since $T\gg_B S$.
\end{proof}
\subsection{Sieving a fixed list of columns}\label{sec:sieve}

\begin{lemma}\label{sieve}
Impose all the restrictions $[U_0Gv_i]\notin\Omega_p$ for $p\le z$
on the bases in a box of Lemma~\ref{frames}, with no prescribed
residue. Left multiplication by $U_0$ preserves the uniform
measure on every $\Gamma_p$. Write $W=ST\,|I_1|\,|I_2|\,|K|/\zeta(2)$.
For $\log z=o(\log S)$ the count is
\begin{equation}\label{sieveexact}
         (1+o(1))\,W P(\mathbf v)+O_{B,C_0}(TS^{3/4}).
\end{equation}
For $2\le z\le S^{c/(Ak)}$ the count is at most
$2W P(\mathbf v)+O_{B,C_0}(TS^{3/4})$, with an absolute
$c>0$. Both estimates are uniform in the columns and box for
fixed $A,k$ and sufficiently large $S$.
\end{lemma}

\begin{proof}
Set $g_p=1-P_p(\mathbf v)$. If $g_p=1$ for some $p$ the
count is zero. Otherwise, by transitivity on the projective
line and the union bound,
\[
                   0\le g_p\le Ak/(p+1).
\]
For any squarefree $m$, the count of bases failing the test
at every $p\mid m$ is
\[
              W\prod_{p\mid m}g_p + O_{\eps,B,C_0}(m^5 T S^{1/2+\eps})
\]
by the Chinese remainder theorem and Lemma~\ref{frames}, summing
over at most $m^3$ residue classes. We can therefore average any
linear combination of such indicators with coefficients of modulus
at most one supported on $m\le S^{1/100}$. Up to $O_{B,C_0}(TS^{3/4})$
we get $W$ times the expectation in the model of independent
failures with probabilities $g_p$.

We give the truncation argument to keep the dependence on $k$
explicit. Use exact inclusion-exclusion for $p\le4Ak$ up to $z$.
For the remaining primes form the blocks
\[
        z^{2^{-j-1}}<p\le z^{2^{-j}},\qquad j=0,1,\ldots
\]
and omit empty ones. For $b_j$ failures in block $j$ put
\[
 U_j=\sum_{i=0}^{2(n+j)}(-1)^i\binom{b_j}{i},\qquad
 D_j=\binom{b_j}{2(n+j)+1}.
\]
Bonferroni's inequalities give $0\le U_j-\ind_{b_j=0}\le D_j$.
The indicator of no failure in these blocks lies between
$\prod U_j$ and $\prod U_j-\sum_j D_j\prod_{l\ne j}U_l$,
by telescoping. Their expansions in squarefree divisibility indicators have coefficients of modulus at
most one since at most one block can contain an extra prime in a
lower-bound term. With the small primes included, every index is
at most
\[
      \left(\prod_{p\le4Ak}p\right)
         z^{\sum_{j\ge0}(2(n+j)+1)2^{-j}}
      =\left(\prod_{p\le4Ak}p\right)z^{4n+6}.
\]

In the independent model, $\sum_{p\text{ in }j}g_p\le C_1 Ak$
by Mertens' bound, and the probability of no failure in the block
is at least $\exp(-2C_1 Ak)$ since $g_p\le1/4$ there.
Writing $l_j=2(n+j)+1$, we obtain
\[
 \frac{\EE D_j}{\prod_{p\text{ in }j}(1-g_p)}
       \le \exp(2C_1 Ak)\frac{(C_1 Ak)^{l_j}}{l_j!}.
\]
For $n\ge C_2 Ak$ with $C_2$ an absolute constant this bound is
at most $2^{-l_j}$. The sum over $j$ tends to zero as $n$ grows.
By block independence the expected upper product is at most
the no-failure probability times $\exp(\sum_j 2^{-l_j})$,
and the expected lower expression is at least the probability
times $1-\exp(\sum_j 2^{-l_j})\sum_j 2^{-l_j}$.

For a subpower cutoff take $n=\lfloor\sqrt{\log S/\log z}\rfloor$.
The support then lies below $S^{1/100}$ for large $S$.
For the upper bound take $n=\lceil C_2 Ak\rceil$ with $C_2\ge2$.
Choosing $c>0$ small enough gives the same support.
The ratio in the upper bound is less than two.
\end{proof}
\section{The correlation estimate in a sector}\label{sec:return}

Here we allow the scale $L$ at which angles are observed to differ
from the expected number $M$ of surviving directions on the circle.
This will let us use the sieve at the spacing of the primes.

\begin{theorem}\label{common}
Let $S\to\infty$, fix $k\ge1$ and take $H=X/L$ with
$H\to\infty$ and $H\le S^{1/(8k)}$.
If $\log z=o(\log S)$, then
\begin{equation}\label{asym}
        \left(\frac{L}{M}\right)^k
           \CC_k^I(\VV,L;f)\ \longrightarrow\ \int f .
\end{equation}
For $2\le z\le S^{c/(Ak)}$ with an absolute $c>0$,
\begin{equation}\label{ub}
        \limsup_{X\to\infty}
        \left(\frac{L}{M}\right)^k
           \CC_k^I(\VV,L;f)\ \le\ 2\int f .
\end{equation}
For $k=1$ there is no condition on $H$. In both formulas the
contribution from first angles within $o(\ell)$ of an endpoint
of $I$, on either side, is $o(1)$ with the same normalization.
\end{theorem}

\begin{lemma}\label{combined}
For each basis and each starred list of columns such that all
$U_0Gv_i$ pass the exclusions, put mass
\[
              \frac{1}{STH^{k-1}V^k}
\]
at $(r,w,t,\bs\eta,\bs\lambda)$. No length or angle condition
is imposed yet. In the range of \eqref{asym} these measures
converge on bounded boxes to
\begin{equation}\label{measure}
           \frac{dr\,dw\,dt\,d\bs\eta\,d\bs\lambda}{\zeta(2)^k},
                 \qquad r>0,\quad 0<t<1 .
\end{equation}
In the range of \eqref{ub} their upper limits on boxes are at most
twice this measure. In the upper-bound range their masses on a fixed box are $O(1)$ also
when $1\le H\le S^{1/(8k)}$ need not tend to infinity.
\end{lemma}
\begin{proof}
For each list with the specified $\eta_i$, the restrictions
on $t$ and all $\lambda_i=s_i+th_i$ cut out a single interval
in $t$, possibly empty. The box thus requires $O(H^{2(k-1)})$
applications of Lemma~\ref{sieve}, since $s_i,h_i=O(H)$.
After normalization the total additive error is
\[
          \ll S^{-1/4}H^{k-1}V^{-k}=o(1),
\]
by $V\gg_A(\log(2S))^{-A}$ and the restriction on $H$.
The main term is the integral of $dr\,dw/\zeta(2)$ times
the expression on the left of \eqref{avg} for the remaining
coordinates. Proposition~\ref{average} gives \eqref{measure},
including the uniform boundedness. For $k=1$ there are no free
columns.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{common}]
As for \eqref{fmap}, split the ordered lists according to a
longest vector in the image under $B$, breaking ties by index,
and use it as the new anchor. Write $x_i=U_0Gv_i$ with $x_1$
now the anchor. We justify this representation and the bounds
on the coordinates first. The angle of the new anchor differs
from the original one by $O_f(1/L)=o(\ell)$ for $k\ge2$, since
$L\ell=ST/H$. For $k=1$ there is no change. Thus the sector
bounds in \eqref{sectorcoords} still hold with a fixed larger
constant, and $|a|\ll_B S$, $|b|\ll_B T$.

The anchors with $|a|\le\sqrt S$ contribute negligibly. There
are $O_B(\sqrt S\,T)$ such anchors even without primitivity or
the sieve. For each primitive anchor there are $O_{B,f}(H)$
choices per neighbor. Indeed
$|\det(x_1,x_i)|\ll_{B,f} H$ by the area formula, and at each
fixed determinant the solutions differ by multiples of $x_1$.
At most three lie in $|Bx_i|\le |Bx_1|$. Hence this part costs
$O(S^{-1/2}V^{-k})=o(1)$ after the normalization, using
\begin{equation}\label{scale}
 \frac1{L\ell}\left(\frac L M\right)^k STH^{k-1}V^k
             =\left(\frac{2D\zeta(2)}{\pi}\right)^k .
\end{equation}

Take the sign giving $a>\sqrt S$ and the unique basis
\eqref{basis}. Orient the other vectors at acute angles
to the anchor after applying $B$. This gives one starred list.
Write $y_i=y(x_i)$ and $u_i=|Bx_i|^2/X$. From \eqref{strip},
\begin{equation}\label{ycoord}
       y_i=\lambda_i y_1+J_X(0,h_i/(aT))^{\mathsf T},
               \qquad h_i=\det(x_1,x_i).
\end{equation}
We have $|\eta_i|\ll_{B,f}1$ and $|y_i|\ll\sqrt{u_i}\le
\sqrt{u_1}$ since all angles lie in the sector enlarged by
$o(\ell)$. Also $|y_1|\ge\sqrt{u_1}$ and $|y_1|\gg_B r$.
The relative error in \eqref{ycoord}, measured against $|y_1|$,
is $O_{B,f}(H/(r^2 ST))=O_{B,f}(H/T)=o(1)$, since $r>S^{-1/2}$.
Thus $|\lambda_i|\ll_{B,f}1$, and we have reached a fixed
bounded box.

The parts with $r\le\delta$ or any $|\lambda_i|\le\delta$ have
upper limiting mass $O_{B,f,k}(\delta)$ by Lemma~\ref{combined}.
On the rest $u=u_1$ is bounded below in the enlarged sector.
Taking the chosen signs makes $\lambda_i$ positive for large
$X$. Uniformly on this region,
\begin{equation}\label{map}
     u_i=u\lambda_i^2+o(1),\qquad
     L\cent{\theta_i-\theta_1}
                   =\frac{D\eta_i}{\pi u\lambda_i}+o(1).
\end{equation}
For the second formula take the tangent of the angle between
$Bx_1$ and $Bx_i$, using determinant $D h_i$ and scalar product
$X(u\lambda_i+o(1))$. Conversely on this bounded box with
$r,\lambda_i>\delta$ and anchor in the sector, the same
formulas specify the lengths, displacements and orientation
up to a uniformly vanishing error.
To compute the limiting volume, put
\[
       P_\ell(\xi)=
       \left(\cos(\pi\ell\xi),\frac{\sin(\pi\ell\xi)}{\ell}\right)^{\mathsf T},
                 \qquad P_0(\xi)=(1,\pi\xi)^{\mathsf T}.
\]
The anchor region is parametrized by
\[
   J_X(r,w)^{\mathsf T}=\pm\sqrt u\,P_\ell(\xi),\qquad
              |\xi|\le\tfrac12,\quad 0<u\le1 .
\]
Here $\xi$ is the angle from the center in units of $\ell$.
Exactly one sign gives $r>0$ except on a null set.
Since $\det(P_\ell,P'_\ell)=\pi$, the absolute Jacobians are
\begin{align}
  dr\,dw &=\frac{\pi}{2D}\,du\,d\xi,\notag\\
  d\eta_i\,d\lambda_i&=\frac{\pi}{2D}\,du_i\,dg_i,
        \qquad u_i=u\lambda_i^2,\quad
        g_i=\frac{D\eta_i}{\pi u\lambda_i} . \label{jac}
\end{align}
The second line holds at fixed $u$ with $\lambda_i>0$.

We detail the passage to the limit since the sectors may move.
Along any subsequence take a further one with $J_X\to J_*$
invertible and $\ell\to\ell_*\in[0,1]$. The displayed polar
maps and their derivatives converge, away from $u=0$, including
when $\ell_*=0$. The limiting anchor region has boundary of
area zero. Indeed it is bounded by two rays, the images at
$u=1$, and the sign cut $r=0$. Away from the boundary the
membership decision is eventually constant, by the explicit
parametrization or its inverse. Endpoint neighborhoods of
relative width tending to zero lie near the two limiting rays.
They have vanishing mass by the box bound of Lemma~\ref{combined}.
This applies also when the original anchor lies just outside the
sector and a different entry is longest. For $\ell_*=1$ the two
endpoint lines agree and the same boundary argument applies.

By \eqref{jac}, ties of radii and boundaries of step tests have
null inverse images. One may cover their compact pieces by
finitely many boxes of arbitrarily small total volume, apply
\eqref{map} on the complement, and approximate $f$ from both
sides by step tests. The reference change has determinant of
absolute value one in the displacements. Let $\delta\downarrow0$
and sum over the longest entries. Integration in $t$ and $\xi$
each gives one. The factors in \eqref{jac} and \eqref{measure}
cancel \eqref{scale}. Every converging parameter subsequence
gives the same limit or upper bound, proving the theorem.
\end{proof}

The box bound and the treatment of $|a|\le\sqrt S$ give, for
$1\le H\le S^{1/(8k)}$ and $2\le z\le S^{c/(Ak)}$,
\begin{equation}\label{short}
 \#\{(x_1,\ldots,x_k)\in\VV^k\ \mathrm{distinct}:\theta_1\in I,\
       \max_{i\ge2}|\cent{\theta_i-\theta_1}|\le C_0 H/X\}
       \ll_{A,k,B,C_0} ST H^{k-1}V^k .
\end{equation}
Only bounded coordinates were used in this estimate.
\section{Local counts, gaps and the cutoff}\label{sec:prob}

\subsection{Reading local laws from correlations}

Suppose $L\ell\to\infty$ and choose $U$ uniformly in $I$.
For disjoint bounded boxes $E_1,\ldots,E_l$ in position and mark
space let $Z_i$ count $(L\cent{\theta-U},u)$ in $E_i$.
A finite additional mark may also be included in $u$. For
nonnegative integers $k_i$ of sum $k\ge1$, form a list $\nu(j)$
in which $i$ occurs $k_i$ times. Define
\begin{equation}\label{obs}
 f(\mathbf u,\gaps)
   =\int_\RR\prod_{j=1}^k\ind_{E_{\nu(j)}}(s+g_j,u_j)\,ds,
               \qquad g_1=0 .
\end{equation}
Expanding the factorial moment $\EE\prod_i (Z_i)_{k_i}$ and
integrating in $s=L\cent{\theta_1-U}$ gives \eqref{corr} with
this test, up to tuples with $\theta_1$ within $O(1/L)$ of an
endpoint of $I$. Their cost is bounded by the corresponding
correlation restricted to this boundary strip and a fixed box.
For $I=\TT$ there is no error. For sifted directions at $L=M$
when $V\to0$, the boundary assertion of Theorem~\ref{common}
makes the error $o(1)$ since $H=X/M\ll_{B,A}(\log(2S))^A$.

By Fubini, $\int f=\prod_i |E_i|^{k_i}$. Therefore convergence
of the correlations to their integrals gives the joint factorial
moments of independent Poisson counts with means $|E_i|$.
The limiting law has a moment generating function near zero,
and bounded higher moments give uniform integrability. The method
of moments gives convergence in distribution.

For gaps, choose a point uniformly among those with angle in $I$.
The count of such points is asymptotic to $L\ell$ by the first
correlation. Applying \eqref{corr} with one extra entry gives
the joint factorial moments for the remaining points in bounded
boxes relative to the chosen point. The test may also restrict
its mark to any box. We obtain the same Poisson process with
an independent mark at the origin. On any bounded interval to
the right, listing the first $j$ points and their marks is continuous
away from ties and endpoints, which have probability zero in
the limit. Equivalently, subdivide into small boxes and use the
second factorial moment to exclude multiple hits in a subinterval.
The probability of fewer than $j$ limiting points up to distance
$T_0$ tends to zero as $T_0\to\infty$. The successive waiting
times are thus independent exponentials of mean one.

\begin{proof}[Completion of Theorem~\ref{farey}]
The full-circle limits now follow from \eqref{fcirc} at $L=1$
and the preceding moment argument. We prove the second line of
\eqref{boxrate} before passing to gaps on a fixed arc. The issue
is that a restriction on the numerator $b$ is a restriction on
a modular inverse in \eqref{basis}. We avoid it by averaging
several nearby copies of the same count.

Fix a box $F$ as in \eqref{boxrate} and set $\mu=|F|$.
Let $Z(U)$ be the number of ordered tuples satisfying its tests
whose first fraction lies in $[U,U+1/N_Q)$ on the circle.
For uniform $U$ on the whole circle,
$\EE Z=C^{\TT}_{k,Q}(F)=\mu+O(H^{-d_k})$.
Also $\EE Z^2=O_{k,m,B}(1)$ since $Z^2$ is bounded by the
$2k$th power of the number of fractions in an interval of
length $(2B+1)/N_Q$, whose moments are bounded by
\eqref{fcirc} and \eqref{obs}.

Take an integer $J$ with $1\le J\le H$ and $D_0=2B+3$.
For $1\le j<J$ the two groups counted by $Z(U)$ and
$Z(U+jD_0/N_Q)$ are disjoint. Let $d$ denote the signed
distance from the first anchor to the second, multiplied by
$N_Q$. Integrating the two anchor restrictions in $U$ gives
$N_Q^{-1}(1-|d-jD_0|)_+$. The triangular factor is the
integral over $0\le v\le1$ of $\ind_{\{|d-jD_0|\le v\}}$.
For each $v$ use \eqref{fcirc} with $2k$ points and $L=J$.
The distances are those within each group and the one distance
between the anchors. They form a tree, so the extended version
of \eqref{fcirc} applies with a fixed bound depending only on $B,k$.
Before division by $J$ the test volume is $2v\mu^2$.
Consequently
\[
 \EE\big[ Z(U) Z(U+jD_0/N_Q)\big]
          =\mu^2+O_{k,m,B}(J^{2k-1} H^{-d_{2k}}).
\]
Averaging $Z(U+jD_0/N_Q)$ for $0\le j<J$ gives a variable
$\overline Z$ satisfying
\[
  \EE|\overline Z-\mu|^2
       \ll_{k,m,B} J^{-1}+J^{2k-1}H^{-d_{2k}}+H^{-d_k}.
\]
With $J=\lfloor H^{d_{2k}/(2k)}\rfloor$ the right side is
$O_{k,m,B}(H^{-2c_k})$. Cauchy--Schwarz bounds the error
in the mean of $\overline Z$ over $I$ by
$O_{k,m,B}(\ell^{-1/2}H^{-c_k})$, where $\ell=|I|$.

Only anchors within $O_B((J+1)/N_Q)$ of an endpoint can
distinguish that mean from $C^I_{k,Q}(F)$. Separation by
$Q^{-2}$ gives $O_B((J+1)H)$ such anchors, each with
$O_{k,B}(H^{k-1})$ lists. The resulting error is
$O_{k,B}((J+1)H^k/(N_Q\ell))$, negligible in the stated range.
This proves \eqref{boxrate}.

For a fixed arc, the one-point count follows by counting
numerators to within $O(1)$ per prime. The endpoint error
in \eqref{obs} is $O_{k,B}(H^k/(N_Q\ell))$ by the same
separation argument. Approximation by boxes now gives all
the required factorial moments and hence the asserted laws
for the process and for the successive gaps.
\end{proof}

\subsection{The nearest prime multiple to an integer}\label{sec:hits}

\begin{corollary}\label{hits}
For $U$ as in Theorem~\ref{farey}, the points
\[
        (\pi(Q)\cent{pU},p/Q),\qquad p\le Q\ \mathrm{prime},
\]
converge locally in distribution to a Poisson process of intensity
$dx\,dr$ on $\RR\times[0,1]$. In particular \eqref{closest} holds.
\end{corollary}

\begin{proof}
First restrict to $r=p/Q\ge\delta>0$. For a bounded first
coordinate $|x|\le K$, the nearest integer to $pU$ is a numerator
$b$ between $1$ and $p-1$, except when $U$ is within
$K/(\delta Q\pi(Q))$ of zero modulo one. This exceptional event
has probability $o(1)$. Each remaining hit corresponds to a
point of Theorem~\ref{farey} by
\[
       t=N_Q\cent{b/p-U},\qquad
       (x,r)=\left(-\frac{\pi(Q)Q}{N_Q} r t,\sqrt u\right).
\]
On the truncated region the map tends to $(t,u)\mapsto
(-2\sqrt u\,t,\sqrt u)$, with absolute Jacobian one. The
probability of any hit with $p<\delta Q$ is at most
$2K\pi(\delta Q)/(\ell\pi(Q))$ by comparison with the
whole-circle law. Let $\delta\downarrow0$. The interval
$[-s/2,s/2]$ now gives \eqref{closest}.
\end{proof}

Only convergence in distribution is claimed here. For $U$
uniform on the circle and $K>0$ fixed, the arc
$\|U\|_{\TT}\le K/(Q\pi(Q))$ places all the primes within
$|x|\le K$. Its contribution to the third factorial moment is
of order $\pi(Q)^2/Q$, which tends to infinity. Also, the
observation point is the integer zero and the multiplier varies
at random. Walker's theorem \cite[Theorem 3]{Walker} concerns pair
correlations among the multiples for almost every fixed multiplier.
A companion paper \cite{Comp} studies local spacings centered
at a prime multiple and the exceptional scales in that problem.
It uses the same input on prime linear forms, with additional
variables for choosing the centers. Neither proof depends on
the other.

\subsection{The criterion for sifted directions}

\begin{proof}[Poisson criterion in Theorem~\ref{main}]
The first correlation in \eqref{asym} gives the count. If
$V\to0$ then $X/M\to\infty$, and \eqref{asym} applies with
$L=M$ at each fixed order. The preceding arguments give all
the asserted limits. If $V$ does not tend to zero, take a
subsequence with $V\ge\eta>0$. Two distinct directions satisfy
\[
 M|\cent{\theta(v)-\theta(v')}|
   \ge\frac{MD}{\pi X}\ge\frac{\eta}{2\zeta(2)}
\]
by the determinant bound. A shorter interval can never contain
two points. This excludes the indicated Poisson limit.
\end{proof}
\subsection{Why the length of the shorter coordinate matters}

\begin{proof}[Sharpness in Theorem~\ref{main}]
Take a subsequence on which $z\ge S^\nu$ for some $\nu>0$.
Choose a fixed $b> \max(2,1/\nu)$ such that
$\omega(b)<e^{-\gamma}$, where $\gamma$ is Euler's constant
and $\omega$ is Buchstab's function. We recall the needed facts
from \cite[pp.~121--122, (1.3)]{Fan}.
One has $\omega(t)=1/t$ on $[1,2]$,
$(t\omega(t))'=\omega(t-1)$ for $t>2$, and
$\omega(t)=e^{-\gamma}+O(t^{-t/2})$. To see that $b$ exists
arbitrarily far out, suppose $\omega(t)-e^{-\gamma}$ is eventually
nonnegative. Then $t(\omega(t)-e^{-\gamma})$ is eventually
nondecreasing and tends to zero. This forces equality on a tail,
which propagates backwards by the differential equation and
contradicts the initial values.

Set $z_0=\min(z,S^{1/b})$. For $p\le z_0$ exclude just the line
spanned by the second column of $U_0$ modulo $p$, leaving all
other tests empty. In \eqref{sectorcoords} this requires the
positive integer $a$ to have no prime divisor up to $z_0$.
Vectors with $a=0$ are excluded. By Mertens' theorem,
\begin{equation}\label{book}
  \frac{V}{\zeta(2)}
   =\prod_{p\le z_0}(1-1/p)\prod_{p>z_0}(1-1/p^2)
     \sim \frac{e^{-\gamma}}{\log z_0}.
\end{equation}
In particular $V\to0$ on the full sequence.

For fixed $r>0$ let $W_X(r)$ be the length in $w$ of the anchor
region in \eqref{sectorcoords}, with $|Bx|\le R$ and
$\theta(x)\in I$. It is a union of at most two intervals,
since the two opposite sectors are convex before the linear
change of variables. The endpoint convention is immaterial
because any bounding ray contains at most one primitive point. The functions $W_X$ are supported on a
fixed bounded interval and have uniformly bounded variation.
Indeed each convex piece has concave section length on its
projection and uniformly bounded diameter. By \eqref{jac},
$\int_0^\infty W_X(r)\,dr=\pi/(2D)$.

On the chosen subsequence $z_0=S^{1/b}$. For each fixed $d>0$,
Buchstab's estimate gives
\[
 \#\{1\le a\le dS : p\nmid a\ \forall p\le z_0\}
              =(d\omega(b)+o(1))S/\log z_0.
\]
The error is uniform for $d$ in a bounded interval starting at
zero by monotonicity and continuity of the limit. Partial summation
against $W_X$ and counting the second coordinate to within $O(1)$
per $a$ give
\[
   \frac{\pi ST}{2D\log z_0}(\omega(b)+o(1))+O_B(S)
\]
before imposing primitivity. For each prime $p>z_0$ up to the largest possible $a$,
the number of pairs with both coordinates divisible by $p$ is
$O_B((S/p)(T/p+1))$. Here $p\ll_B S\ll_B T$. The total loss is
$O_B(ST/z_0)$. Thus the ratio of the actual count to $M\ell$
tends to $e^\gamma\omega(b)<1$.

Finally, the mean count in a unit interval at scale $M$ around
$U$ differs from that ratio by $o(1)$. The possible loss at
the endpoints is $O_B((1+X/M)/(M\ell))=o(1)$ by deterministic
separation and \eqref{book}. Convergence to a Poisson variable
of mean one would force the lower limit of the means to be at
least one, by truncation. This proves the failure even in
distribution.
\end{proof}

\section{Gaussian prime angles}\label{sec:gauss}
\begin{proof}[Proof of Theorem~\ref{primes}]
Write $h=2$ for $\theta$ and $h=4$ for $2\theta$. We lift
each ideal to $h$ primitive directions modulo sign at squared
radius at most $X'=hX/2$. For a generator $v$ of norm $p$ take
$v,\ii v$ and, when $h=4$, also $(1+\ii)v,\ii(1+\ii)v$.
The last two vectors are primitive since their norm $2p$ is
squarefree. The lifted directions are distinct even across
ideals. Indeed a primitive line fixes its vector up to sign,
its norm determines whether the extra factor is present,
and removing that factor recovers the ideal.
Their angles modulo $\pi$ in turns are exactly the inverse
images of the observed angle under multiplication by $h$.

Use $B$ the identity matrix and exclude $a^2+b^2\equiv0\bmod p$
at odd primes only. The factor is $(p-1)/(p+1)$ at odd split
primes and one otherwise, so $V\asymp1/\log(2z)$.
For the whole circle use $z=X^{c/(4k)}$ in \eqref{ub}, with
$c\le1/4$. Then $S=\sqrt{X'}$ and $M/N\ll k$ with $M$ calculated
at $X'$. For an arc as in the theorem, its inverse image is $h$
arcs of length $\ell/h$. Each has $S\ge \sqrt{X'}\ell/h\gg X^\eps$.
Use $z=X^{c\eps/(4k)}$ on each, giving $M/N\ll k/\eps$.

For each ordered tuple contributing to \eqref{primb} choose a
lift of its first angle. Each other angle has a unique lift
within $O_f(1/N)$, with displacement divided by $h$.
A nonzero integer determinant for each such pair forces both
squared lengths to be $\gg_f N^2/X'$. The underlying primes
therefore exceed $z$ for large $X$ and all lifts pass the sieve.

Apply \eqref{ub} at $L=hN$, so that $X'/L=X/(2N)\sim(\log X)/2$.
The new radial marks are $u'_i=c_i u_i$, with $c_i=1$ for $h=2$
and $c_i\in\{1/2,1\}$ for $h=4$. Extend $f$ by zero off its mark
range. Summing $f((u'_i/c_i)_i,\gaps)$ over the possible patterns
majorizes the desired test and has integral at most
$(3/2)^k\int f$ by substitution. The $h$ choices of first lift
cancel the factor $h$ in $L$, or equivalently one averages
the correlations over the $h$ inverse arcs. This proves
\eqref{primb} in both ranges.

To prove \eqref{small} first take $\delta\le1/N$. If
$\delta<c_4/X$ for a small absolute $c_4>0$, the determinant
bound leaves no pair. Otherwise take $H=\max(1,X'\delta)$.
The same lifts survive and \eqref{short} bounds the count by
\[
       \ll_k X H^{k-1}(\log X)^{-k}
       \ll_k N(N\delta)^{k-1}.
\]
For $\delta\ge1/N$ partition the circle into $N$ equal arcs
with counts $n_j$. The bound just proved in all orders up to
$k$ implies $\sum_j n_j^k\ll_k N$, by expansion in falling
factorials. Each anchor arc can meet its partners in a union
of $O(N\delta)$ neighboring arcs. Expanding the product of
counts, every fixed choice of $k-1$ offsets gives
\[
 \sum_j n_j n_{j+h_2}\cdots n_{j+h_k}
                   \le \sum_j n_j^k
\]
by H\"older's inequality and cyclic translation. Summing over
the offsets establishes \eqref{small}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{orders}]
An ordered tuple in an arc of length $s/N$ has all its
displacements at most $s/N$ and is covered with probability at
most $s/N$. This proves the uniform bound by \eqref{small}.
For fixed $s$ use \eqref{obs} and \eqref{primb}. The case $k=1$
is exact. Every subsequential limit $Z$ satisfies
$\EE(Z)_k\le(Ck)^k s^k$, by truncation. Since
$k!\ge(k/\ee)^k$, the binomial expansion shows that
$\EE(1+t)^Z<\infty$ for $0<t<1/(\ee Cs)$.

Start now at a uniformly chosen member of $\GG_X$.
If the first $j$ normalized gaps belong to a fixed bounded box
in $\RR_{\ge0}^j$, the $j$ successive points realize the
corresponding vector of partial sums as displacements.
Ignoring consecutiveness only increases the count. The linear
map taking gaps to partial sums has determinant one, so
\eqref{primb} bounds the upper limiting probability by
$(C(j+1))^{j+1}$ times the volume of the box. The estimate
passes to any weak limit by using open boxes and implies
the density bound. The family is tight because each coordinate
has mean one by cyclic summation.
\end{proof}

\subsection{A distinction between typical arcs and high moments}

Return to the angle $\theta=2\arg(v)/\pi$.
Counting all Gaussian prime ideals adds the prime above two
and $I_X\sim\sqrt X/\log X$ inert prime ideals, all the latter
at angle zero. The split directions are separated from both
added directions by $\gg X^{-1/2}$, by taking determinants
with $(1,0)$ and $(1,1)$ and their unit rotations.
Write $\widetilde Z_X(s)$ for the count including the added
ideals, with the same arc length $s/N$ as before. At fixed
$s>0$ the two counts differ with probability at most $2s/N$.
Nevertheless, for every fixed $k\ge2$ and sufficiently large $X$,
\[
 \EE(\widetilde Z_X(s))_k=\EE(Z_X(s))_k+\frac{s}{N}(I_X)_k .
\]
The added term tends to zero at $k=2$. At every fixed $k\ge3$
it dominates the moment, which is asymptotic to
$s X^{k/2-1}/(\log X)^{k-1}$. A weak limit alone would miss
this distinction.

If instead $s=N/K\to0$, then $\EE(\widetilde Z_X(s))_2
\ll s^2+s/\log X$ by Corollary~\ref{orders}. Since the mean
is $(N+I_X+1)/K$, the variance is asymptotic to that mean
throughout the range $N=o(K)$. This is the sparse regime
discussed in \cite[Section 1.2]{RW}. The correlations in
Theorem~\ref{primes} do not give a variance asymptotic when
$K\asymp N$.

\subsection{The remaining obstacle for Gaussian primes}

For prime denominators the primality conditions involved only
one row of the basis. A Gaussian norm uses both rows related
by $ad-bc=1$.
The local factor average in Proposition~\ref{average} is exact
in the limit. The distinction between the two parts of
Theorem~\ref{common} enters at Lemma~\ref{sieve}. To reach the
primes themselves one would need to count bases for which all the
specified norms are prime. At a subpower cutoff the number of
inclusion-exclusion terms allowed in each block tends to infinity.
At a fixed power of $X$ it remains bounded in this proof.
The local calculation alone cannot replace this missing estimate.

\section{Counting steps in the Farey list}\label{sec:steps}

Welch \cite{Welch} records a question of Huxley. Starting at a
real number, how many entries of the full Farey list must one
pass to find a prime denominator? Welch gives a bound valid at
every starting position. We give a distribution for a random
start and a prescribed direction. Both the choice of start and
the distinction between steps and distance matter here.

Count reduced fractions of denominator at most $Q$ once on the
circle, including $0/1$. Their number is
$M_Q=\sum_{q\le Q}\varphi(q)\sim 3Q^2/\pi^2$. Put
\[
 b_Q=M_Q/N_Q\sim (6/\pi^2)\log Q.
\]
Each time we reach a prime denominator, start the count again.
Count the last entry of each run but exclude its starting point.

\begin{theorem}[Waiting in the full list]\label{wait}
Start at a uniform point of the circle, or at a uniformly chosen
member of $\mathcal F_Q$. Let $W_1,\ldots,W_j$ count the full
Farey entries passed on the way to each of the next $j$ prime
denominators, in order. For fixed $j$,
\[
             (W_1,\ldots,W_j)/b_Q
                \ \Longrightarrow\ (E_1,\ldots,E_j),
\]
where the $E_i$ are independent exponentials of mean one.
The result holds in either fixed direction.
\end{theorem}

\begin{proof}
Let $C(x,h)$ count full Farey entries in $(x,x+h]$, clockwise,
and let $U$ be uniform on the circle. First we show that for
each fixed $t>0$,
\begin{equation}\label{clock}
               C(U,t/N_Q)/b_Q\longrightarrow t
                        \quad\text{in probability}.
\end{equation}
For fixed $A>0$, $Z=C(U,A/M_Q)$ has mean $A$. Its variance
has limit
\[
 A+2\int_0^A(A-v)(g_2(v)-1)\,dv=O(A\log(2+A))
 \qquad(A\ge1).
\]
Indeed two entries at scaled separation $v$ share a set of
starting positions of length $(A-v)_+/M_Q$. Apply the full
Farey pair law of Boca and Zaharescu \cite[Theorem 2]{BZ},
whose density $g_2$ is locally integrable, vanishes near zero
and equals $1+O(1/v)$ at infinity. Split the longer interval
into $\lfloor tb_Q/A\rfloor$ pieces of length $A/M_Q$ and a
remainder. By translation invariance and the triangle inequality,
\[
 \limsup_{Q\to\infty}\EE|C(U,t/N_Q)/b_Q-t|
           \ll t\sqrt{\log(2+A)/A}.
\]
The remainder costs at most $2A/b_Q$ before passage to the limit.
Let $A$ grow. No independence of consecutive pieces is needed.

The same conclusion in probability holds for a uniform prime
fraction $X$. Indeed, fix $0<e<t$. For each prime fraction
$x\in(U,U+e/N_Q]$,
\[
 C(U,t/N_Q)-C(U,e/N_Q)\le C(x,t/N_Q)
                \le C(U,(t+e)/N_Q).
\]
Given a tolerance larger than $2e$, by \eqref{clock} the two
bounds divided by $b_Q$ are within that tolerance of $t$ outside
an event of probability $o(1)$. The number of prime fractions
in the short interval has bounded second moment by
Theorem~\ref{farey}. By Cauchy--Schwarz the expected number of
bad starts there is $o(1)$. It also equals $e$ times the fraction
of bad starts among $\mathcal F_Q$. This proves the transfer.

For either start, monotonicity and a finite grid make
\eqref{clock} uniform in $t$ on each compact interval.
By Theorem~\ref{farey} the scaled distances to the first $j$
arrivals converge jointly to the partial sums of the $E_i$.
They are therefore bounded in probability. Evaluate the uniform
estimate at those distances and subtract consecutive counts.
Reflection gives the other direction.
\end{proof}

\subsection{When a pair test misses large groups}

Xiao \cite[Theorems 2.1 and 2.4]{Xiao} gives a pair criterion
for sets of prime denominators and expresses higher correlations
as simultaneous congruence counts. Theorem~\ref{farey} evaluates
the higher correlations for all primes and for fixed reduced
progressions. The following example shows why the pair criterion
alone cannot give this conclusion.

\begin{proposition}\label{four}
There is a fixed infinite set of primes for which the fractions
with denominators in the set up to $Q$ have Poisson pair
correlation, yet the normalized four-point count in a fixed
bounded box is unbounded. The box can require all four points
to stay a positive scaled distance apart.
\end{proposition}

\begin{proof}
For each sufficiently large $j$ let $X=3^j$ and
$H=\lfloor X^{2/5}\rfloor$. Partition $[X,2X)$ into intervals
of length at most $H$. By the prime number theorem one contains
$n\gg H/\log X$ primes. Keep all primes in one such interval
per stage. Write $M$ for the number of retained fractions up
to the current cutoff $Q$. For $X\le Q<3X$ the preceding stage
gives $M\gg X^{7/5}/\log X$. Thus $\max p=o(M)$ over retained
denominators, so $\sum p^2\le(\max p)\sum p=o(M^2)$.
Xiao's pair criterion applies.

Now set $Q=2X$. Summing the trivial bound over stages gives
$M\ll X^{7/5}$. Put $a=\lceil X^2/(MH)\rceil$. Then $1\le a<X$
for large $X$, and $MaH/X^2\to1$. Order the $n$ primes of this
stage and form seven consecutive groups of size $\lfloor n/7\rfloor$,
ignoring any remainder. Pick one prime from groups 1, 3, 5 and 7.
Between any two chosen primes lies an entire group. Its span
is $\gg H$ by the Brun--Titchmarsh inequality
\cite[Theorem 2]{MV}, since for small fixed $c>0$ an interval of
length $cH$ contains at most $2cH/\log(cH)$ primes.
Thus for each chosen pair
\[
              M|a/p-a/q|=Ma|p-q|/(pq)\asymp1.
\]
Use the largest denominator as anchor. The three positive scaled
displacements have pairwise separations bounded below as well.
Cover their range by finitely many small boxes enforcing these
separations. At least one box, along a subsequence, receives
normalized mass
\[
        \gg n^4/M\gg X^{1/5}/(\log X)^4\longrightarrow\infty .
\]
This uses just one numerator at each stage.
\end{proof}


\begin{thebibliography}{99}
\small
\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}
\bibitem{BCZ} F. P. Boca, C. Cobeli and A. Zaharescu,
\href{https://doi.org/10.1007/s002200000250}{Distribution of lattice
points visible from the origin},
Comm. Math. Phys. \textbf{213} (2000), 433--470.

\bibitem{BZ} F. P. Boca and A. Zaharescu,
\href{https://doi.org/10.1112/S0024610705006629}{The correlations
of Farey fractions}, J. London Math. Soc. (2) \textbf{72} (2005), 25--39.

\bibitem{Fan} K. Fan,
\href{https://doi.org/10.1016/j.jnt.2024.01.008}{Numerically explicit
estimates for the distribution of rough numbers},
J. Number Theory \textbf{260} (2024), 120--150.

\bibitem{Comp} Z. Gao, Poisson statistics and exceptional scales
for prime multiples, \href{https://hexagonmath.org/abs/2612.04972}{Hexagon 2612.04972} (2026).

\bibitem{GK} A. Granville and P. Kurlberg,
\href{https://doi.org/10.1016/j.aim.2008.04.001}{Poisson statistics
via the Chinese remainder theorem},
Adv. Math. \textbf{218} (2008), 2013--2042.

\bibitem{Gal} P. X. Gallagher,
\href{https://doi.org/10.1112/S0025579300016442}{On the distribution
of primes in short intervals}, Mathematika \textbf{23} (1976), 4--9.

\bibitem{IK} H. Iwaniec and E. Kowalski, \emph{Analytic Number Theory},
Amer. Math. Soc. Colloq. Publ. \textbf{53}, Amer. Math. Soc., 2004.

\bibitem{JT} O. J\"arviniemi and J. Ter\"av\"ainen,
\href{https://doi.org/10.4171/RMI/1452}{Gaussian almost primes in
almost all narrow sectors}, Rev. Mat. Iberoam. \textbf{40} (2024),
1293--1350.

\bibitem{KL} P. Kurlberg and S. Lester,
\href{https://doi.org/10.1007/s00222-025-01324-1}{Poisson spacing
statistics for lattice points on circles},
Invent. Math. \textbf{240} (2025), 537--585.

\bibitem{Leng} J. Leng,
\href{https://arxiv.org/abs/2312.10772v5}{Efficient equidistribution
of nilsequences}, arXiv:2312.10772v5 (2024).

\bibitem{Lu} M. Lu,
\href{https://doi.org/10.1002/mana.12027}{Correlations of fractions
whose denominators are products of primes},
Math. Nachr. \textbf{298} (2025), 2263--2281.

\bibitem{MS} J. Marklof and A. Str\"ombergsson,
\href{https://arxiv.org/abs/0706.4395}{The distribution of free path
lengths in the periodic Lorentz gas and related lattice point problems},
Ann. of Math. (2) \textbf{172} (2010), 1949--2033.

\bibitem{MV} H. L. Montgomery and R. C. Vaughan,
\href{https://doi.org/10.1112/S0025579300004708}{The large sieve},
Mathematika \textbf{20} (1973), 119--134.

\bibitem{NS} A. Nevo and P. Sarnak,
\href{https://doi.org/10.1007/s11511-010-0057-4}{Prime and almost
prime integral points on principal homogeneous spaces},
Acta Math. \textbf{205} (2010), 361--402.

\bibitem{RW} Z. Rudnick and E. Waxman,
\href{https://doi.org/10.1007/s11856-019-1867-5}{Angles of Gaussian
primes}, Israel J. Math. \textbf{232} (2019), 159--199.

\bibitem{TT} T. Tao and J. Ter\"av\"ainen,
\href{https://doi.org/10.4171/JEMS/1404}{Quantitative bounds for
Gowers uniformity of the M\"obius and von Mangoldt functions},
J. Eur. Math. Soc. \textbf{27} (2025), 1321--1384.

\bibitem{Walker} A. Walker,
\href{https://doi.org/10.1112/S002557931700050X}{The primes are not
metric Poissonian}, Mathematika \textbf{64} (2018), 230--236.

\bibitem{Welch} D. E. Welch,
\href{https://doi.org/10.4064/aa134-1-7}{Farey fractions with prime denominators},
Acta Arith. \textbf{134} (2008), 93--99.

\bibitem{WY} E. Waxman and N. Yesha,
\href{https://doi.org/10.1007/s00605-024-01983-x}{On the number
of lattice points in thin sectors},
Monatsh. Math. \textbf{204} (2024), 641--658.

\bibitem{Xiao} J. Xiao,
\href{https://www.ideals.illinois.edu/items/45576}{Distribution of
some arithmetic sequences}, Ph.D. thesis, University of Illinois at
Urbana-Champaign, 2013.

\bibitem{XZ} M. Xiong and A. Zaharescu,
\href{https://doi.org/10.1016/j.jnt.2007.12.006}{Pair correlation
of rationals with prime denominators},
J. Number Theory \textbf{128} (2008), 2795--2807.

\bibitem{XZlocal} M. Xiong and A. Zaharescu,
\href{https://doi.org/10.4064/aa154-1-2}{Pair correlation of lattice
points with prime constraint}, Acta Arith. \textbf{154} (2012), 29--43.
\end{thebibliography}
\end{document}